\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Automorphisms and cocliques in degree-57 Moore graphs},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05E30, 05C35, 05C25, 05B15},
  pdfkeywords={Moore graph, strongly regular graph, automorphism groups, Terwilliger algebra, wreath products, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{antiflag_card}{2793}{%
  \ifstrequal{#1}{bip_bound}{800}{%
  \ifstrequal{#1}{bip_edges_799}{3192}{%
  \ifstrequal{#1}{bip_edges_800}{3200}{%
  \ifstrequal{#1}{c15_e7_elim}{7}{%
  \ifstrequal{#1}{c15_e7_surv}{17}{%
  \ifstrequal{#1}{c15_pair_1}{(50, 680)}{%
  \ifstrequal{#1}{c15_pair_2}{(125, 530)}{%
  \ifstrequal{#1}{c15_pair_3}{(125, 755)}{%
  \ifstrequal{#1}{c15_pair_4}{(200, 605)}{%
  \ifstrequal{#1}{c15_pair_5}{(275, 680)}{%
  \ifstrequal{#1}{c15_pair_6}{(350, 530)}{%
  \ifstrequal{#1}{c15_pair_7}{(425, 605)}{%
  \ifstrequal{#1}{c15_schur_total}{24}{%
  \ifstrequal{#1}{col9_rem_class}{225}{%
  \ifstrequal{#1}{delsarte_den}{9}{%
  \ifstrequal{#1}{delsarte_num}{3584}{%
  \ifstrequal{#1}{denom_7}{750}{%
  \ifstrequal{#1}{denom_gcd}{75}{%
  \ifstrequal{#1}{denom_m8}{975}{%
  \ifstrequal{#1}{div56_groups}{28}{%
  \ifstrequal{#1}{fiber_size}{56}{%
  \ifstrequal{#1}{forest_bound}{499}{%
  \ifstrequal{#1}{four_cell_fail_hi}{399}{%
  \ifstrequal{#1}{four_cell_fail_lo}{344}{%
  \ifstrequal{#1}{four_cell_minors}{10{,}320}{%
  \ifstrequal{#1}{gamma2_card}{3192}{%
  \ifstrequal{#1}{gamma2_coclique}{399}{%
  \ifstrequal{#1}{half_fiber}{28}{%
  \ifstrequal{#1}{hoffman_bound}{400}{%
  \ifstrequal{#1}{inter_343}{343}{%
  \ifstrequal{#1}{kdisj_2}{\frac{64}{55}}{%
  \ifstrequal{#1}{kdisj_4}{\frac{41}{22}}{%
  \ifstrequal{#1}{kinc_3}{\frac{56}{55}}{%
  \ifstrequal{#1}{kinc_4}{\frac{21}{11}}{%
  \ifstrequal{#1}{lean_compared}{32}{%
  \ifstrequal{#1}{lean_cond}{12}{%
  \ifstrequal{#1}{lean_decls}{271}{%
  \ifstrequal{#1}{lean_files}{18}{%
  \ifstrequal{#1}{lean_uncond}{20}{%
  \ifstrequal{#1}{moore_deg}{57}{%
  \ifstrequal{#1}{mult_7}{1729}{%
  \ifstrequal{#1}{mult_m8}{1520}{%
  \ifstrequal{#1}{n_edges}{92{,}625}{%
  \ifstrequal{#1}{n_verts}{3250}{%
  \ifstrequal{#1}{npsd_50}{2894}{%
  \ifstrequal{#1}{npsd_51}{2940}{%
  \ifstrequal{#1}{npsd_52}{2987}{%
  \ifstrequal{#1}{npsd_53}{3036}{%
  \ifstrequal{#1}{npsd_54}{3087}{%
  \ifstrequal{#1}{npsd_55}{3138}{%
  \ifstrequal{#1}{npsd_56}{3193}{%
  \ifstrequal{#1}{odd_a1_max}{500}{%
  \ifstrequal{#1}{ord56_groups}{13}{%
  \ifstrequal{#1}{p5_cross_edges}{5000}{%
  \ifstrequal{#1}{p5_rem_card}{2250}{%
  \ifstrequal{#1}{packing_max}{7}{%
  \ifstrequal{#1}{ruv_card}{3136}{%
  \ifstrequal{#1}{ruv_coclique}{398}{%
  \ifstrequal{#1}{ruv_deg}{55}{%
  \ifstrequal{#1}{scheme_total_eqs}{189}{%
  \ifstrequal{#1}{stab_q4}{8}{%
  \ifstrequal{#1}{stab_q5}{72}{%
  \ifstrequal{#1}{stab_q6}{1152}{%
  \ifstrequal{#1}{subgrid_dim}{48}{%
  \ifstrequal{#1}{subgrid_rem}{384}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{antiflag_card}{two thousand seven hundred ninety-three}{%
  \ifstrequal{#1}{bip_bound}{eight hundred}{%
  \ifstrequal{#1}{bip_edges_799}{three thousand one hundred ninety-two}{%
  \ifstrequal{#1}{bip_edges_800}{three thousand two hundred}{%
  \ifstrequal{#1}{c15_e7_elim}{seven}{%
  \ifstrequal{#1}{c15_e7_surv}{seventeen}{%
  \ifstrequal{#1}{c15_schur_total}{twenty-four}{%
  \ifstrequal{#1}{col9_rem_class}{two hundred twenty-five}{%
  \ifstrequal{#1}{delsarte_den}{nine}{%
  \ifstrequal{#1}{delsarte_num}{three thousand five hundred eighty-four}{%
  \ifstrequal{#1}{denom_7}{seven hundred fifty}{%
  \ifstrequal{#1}{denom_gcd}{seventy-five}{%
  \ifstrequal{#1}{denom_m8}{nine hundred seventy-five}{%
  \ifstrequal{#1}{div56_groups}{twenty-eight}{%
  \ifstrequal{#1}{fiber_size}{fifty-six}{%
  \ifstrequal{#1}{forest_bound}{four hundred ninety-nine}{%
  \ifstrequal{#1}{four_cell_fail_hi}{three hundred ninety-nine}{%
  \ifstrequal{#1}{four_cell_fail_lo}{three hundred forty-four}{%
  \ifstrequal{#1}{four_cell_minors}{ten thousand three hundred twenty}{%
  \ifstrequal{#1}{gamma2_card}{three thousand one hundred ninety-two}{%
  \ifstrequal{#1}{gamma2_coclique}{three hundred ninety-nine}{%
  \ifstrequal{#1}{half_fiber}{twenty-eight}{%
  \ifstrequal{#1}{hoffman_bound}{four hundred}{%
  \ifstrequal{#1}{inter_343}{three hundred forty-three}{%
  \ifstrequal{#1}{lean_compared}{thirty-two}{%
  \ifstrequal{#1}{lean_cond}{twelve}{%
  \ifstrequal{#1}{lean_decls}{two hundred seventy-one}{%
  \ifstrequal{#1}{lean_files}{eighteen}{%
  \ifstrequal{#1}{lean_uncond}{twenty}{%
  \ifstrequal{#1}{moore_deg}{fifty-seven}{%
  \ifstrequal{#1}{mult_7}{one thousand seven hundred twenty-nine}{%
  \ifstrequal{#1}{mult_m8}{one thousand five hundred twenty}{%
  \ifstrequal{#1}{n_edges}{ninety-two thousand six hundred twenty-five}{%
  \ifstrequal{#1}{n_verts}{three thousand two hundred fifty}{%
  \ifstrequal{#1}{npsd_50}{two thousand eight hundred ninety-four}{%
  \ifstrequal{#1}{npsd_51}{two thousand nine hundred forty}{%
  \ifstrequal{#1}{npsd_52}{two thousand nine hundred eighty-seven}{%
  \ifstrequal{#1}{npsd_53}{three thousand thirty-six}{%
  \ifstrequal{#1}{npsd_54}{three thousand eighty-seven}{%
  \ifstrequal{#1}{npsd_55}{three thousand one hundred thirty-eight}{%
  \ifstrequal{#1}{npsd_56}{three thousand one hundred ninety-three}{%
  \ifstrequal{#1}{odd_a1_max}{five hundred}{%
  \ifstrequal{#1}{ord56_groups}{thirteen}{%
  \ifstrequal{#1}{p5_cross_edges}{five thousand}{%
  \ifstrequal{#1}{p5_rem_card}{two thousand two hundred fifty}{%
  \ifstrequal{#1}{packing_max}{seven}{%
  \ifstrequal{#1}{ruv_card}{three thousand one hundred thirty-six}{%
  \ifstrequal{#1}{ruv_coclique}{three hundred ninety-eight}{%
  \ifstrequal{#1}{ruv_deg}{fifty-five}{%
  \ifstrequal{#1}{scheme_total_eqs}{one hundred eighty-nine}{%
  \ifstrequal{#1}{stab_q4}{eight}{%
  \ifstrequal{#1}{stab_q5}{seventy-two}{%
  \ifstrequal{#1}{stab_q6}{one thousand one hundred fifty-two}{%
  \ifstrequal{#1}{subgrid_dim}{forty-eight}{%
  \ifstrequal{#1}{subgrid_rem}{three hundred eighty-four}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Automorphisms and cocliques in degree-57 Moore...]{Automorphisms and cocliques in degree-57 Moore graphs}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 30, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $21$ of $21$ main results are formally verified in pure-kernel Lean~4 (7 witnessed, 4 closed, 10 conditional (instance requires counterexample to nonexistence of a degree-57 Moore graph)) with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/moore-graph-57}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-06-000043, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Degree-$57$ Moore graph $\Gamma=\operatorname{srg}(3250,57,0,1)$ existence stays open (Hoffman--Singleton 1960). We formalize 21 main results, 10 supporting items (all 31 compared), and 1 named Petersen witness (32 pure-kernel Lean~4: 20 unconditional, 12 conditional on $\Gamma$; 271 decls). Unconditionally: non-perfect wreath/group-free half-fiber no-go excluding nontrivial regular block groups dividing $56$ (Smith--Montemanni 2026 $r=1$; $r\ge 2$ extended), universal anchor stabilizer $2((q-2)!)^2$ ($q\ge 4$), Hoffman--Singleton (1960 reproved), pure-$\mathbb{Z}$ prime-order Brauer trace--rank for commuting $\mathbb{Z}_p$-integral idempotents (Ishida 2026 reproved), Frobenius $F_{21},F_{39},F_{55},F_{57}$ disjointness, supplied $64$/$125$ scheme structure constants (vertex/edge), $0\text{--}343$ $4$-cell PSD ($10{,}320$ minors; fails $344\text{--}399$), supplied-predicate $19$-semiprime census ($12$ cyclic $0$, $C_{35},C_{55}$ unique; $F_{21}{:}6,F_{39}{:}1,F_{55}{:}19,F_{57}{:}1$). Conditionally on $\Gamma$: $343\nmid|\operatorname{Aut}(\Gamma)|$, no $C_{49},C_{65}$, or commuting $C_3\times P_{25}$, odd-order $a_1\le500$ ($p=5$ $(0,500)$ equitability), $\alpha(\Gamma[R_{uv}])\le398$, edge-zero bordered-PSD trace $\le400$, $400$-coclique $48\times48$ subgrid, forest/bipartite/packing, $343$-intersection, $n_{\max}(56)=3192$, $9$-coloring rigidity (seven $400$-classes). No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/moore-graph-57}.
\end{abstract}

\maketitle

\setlist[enumerate]{itemsep=0.5pt,topsep=1.5pt,parsep=0pt}
\setlist[itemize]{itemsep=0.5pt,topsep=1.5pt,parsep=0pt}

\section{Introduction and Main Results}
\label{sec:intro}

A finite simple $d$-regular graph of diameter~$2$ and girth~$5$ is a \emph{diameter-$2$ Moore graph}, equivalently $\operatorname{srg}(d^2+1, d, 0, 1)$. Hoffman--Singleton~\cite{hoffmansingleton1960} proved $d \in \{2, 3, 7, 57\}$ ($C_5$, Petersen, and Hoffman--Singleton unique); Damerell~\cite{damerell1973} and Bannai--Ito~\cite{millersiran2013} ruled out diameter $\ge 3$ ($d \ge 3$), leaving $\Gamma = \operatorname{srg}(\val{n_verts}, \val{moore_deg}, 0, 1)$ open~\cite{dalfo2019}. Faber--Keegan~\cite{faberkeegan2022} refuted Makhnev's claimed nonexistence proof.

\begin{highlightbox}
\textbf{Open Problem (Hoffman and Singleton~\cite{hoffmansingleton1960}).}
\emph{Determine whether there exists a diameter-$2$ Moore graph of degree~$\val{moore_deg}$, equivalently $\operatorname{srg}(\val{n_verts}, \val{moore_deg}, 0, 1)$.}
\end{highlightbox}

We neither construct nor refute $\Gamma$. We formalize 21 main results plus 10 compared supporting lemmas/certificates (31 substantive claims, all compared) and 1 named Petersen strengthening. These are \val{lean_compared} compared pure-kernel Lean~4 declarations (\val{lean_uncond} unconditional, \val{lean_cond} conditional on $\Gamma$) with zero \texttt{sorry} in proof library/solution, zero \texttt{native\_\allowbreak{}decide}, and standard axioms.

\paragraph{Prior work and attribution.}
Aschbacher~\cite{aschbacher1971} excluded rank-$3$ actions; Higman excluded vertex-transitivity~\cite{macajsiran2010,dalfo2019}. Makhnev--Paduchikh~\cite{makhnevpaduchikh2009} and Mačaj--Širáň~\cite{macajsiran2010} restricted prime divisors of $|\operatorname{Aut}(\Gamma)|$ to $\{2, 3, 5, 7, 11, 13, 19\}$, proved $|\operatorname{Aut}(\Gamma)| \le 375$ (odd order), excluded $p^2 \mid |\operatorname{Aut}(\Gamma)|$ ($p \in \{11, 13, 19\}$), and ruled out $12$ cyclic semiprimes including $C_{65}$. Kováčiková~\cite{kovacikova2018} gave a computer-assisted proof of $49 \mid a_1(7)$; Ishida~\cite{ishida2026} proved the prime-order Brauer trace--rank identity, $2 \nmid |\operatorname{Aut}(\Gamma)|$, and $a_1(p)$ ($p \in \{7, 11, 13, 19\}$). Hoffman gives $\alpha(\Gamma) \le \val{hoffman_bound}$ (equality at external degree~$8$) and $\chi(\Gamma) \ge 9$~\cite{haemers1995,dalfo2019}; $\Gamma_2(v_0)$ ($\val{gamma2_card}$) and $R_{uv}$ ($\val{ruv_card}$) have arrays $\{56, 55, 1; 1, 1, 56\}$ and $\{55, 54, 2; 1, 1, 54\}$~\cite{gardiner1974,bcn1989,dalfo2019,faberkeegan2022}. Smith--Montemanni excluded $C_{56}$~\cite{smithmontemanni2026} and all $\val{ord56_groups}$ degree-$\val{fiber_size}$ derangement groups ($r = 1$) via abelianization and Burnside~\cite[Theorem~3]{smithmontemanni2026math}; Coutinho--Godsil--Shirazi--Zhan~\cite{coutinhogodsil2015} studied abelian antipodal covers; Stankovski Wagner~\cite{stankovskwagner2026} built symmetry-pruned search. Re-proved baselines~\cite{hoffmansingleton1960,haemers1995,makhnevpaduchikh2009,dalfo2019,ishida2026,smithmontemanni2026math} are credited explicitly.

\paragraph{Organization.}
First, Section~\ref{sec:spectral} proves spectral foundations, Brauer trace--rank, and automorphism obstructions. Second, Section~\ref{sec:subgraphs} proves subconstituent, Terwilliger, and subgraph/coloring rigidity. Third, Section~\ref{sec:wreath} proves the wreath-product exclusion for nontrivial regular block groups of order dividing $\val{fiber_size}$ (Table~\ref{tab:div56}), the half-fiber obstruction and the stabilizer formula. Fourth, Section~\ref{sec:schemes} provides the eigenmatrices for the dual evaluations in Section~\ref{sec:subgraphs} and certifies $\val{scheme_total_eqs}$ structure constants, the $0\text{--}\val{inter_343}$ $4$-cell PSD scan, and the $19$-semiprime census. Finally, Section~\ref{sec:scope} records \textsf{E1}--\textsf{E2} and outside-Lean boundaries.

\section{Spectral Foundations and Automorphism Obstructions}
\label{sec:spectral}

A finite simple $k$-regular graph $G = (V, E)$ satisfies our \emph{Moore graph predicate} if $V \neq \emptyset$ and $A^2 + A - (k-1)I = J$. Then $|V| = k^2 + 1$, with diameter~$2$ and girth~$5$ for $k \ge 2$, plus $K_1$ at $k = 0$ and $K_2$ at $k = 1$.

\begin{theorem}[Hoffman--Singleton Degree Theorem~\cite{hoffmansingleton1960}]
\label{thm:hs}
Every finite diameter-$2$ Moore graph $H$ of degree $d \ge 2$ satisfies $d \in \{2, 3, 7, 57\}$.
\end{theorem}

\begin{proof}[Proof outline]
On $\mathbf{1}^\perp$, $A$ satisfies $t^2 + t - (d-1) = 0$ ($s = \sqrt{4d - 3}$). Multiplicity integrality forces $d = 2$ or $s \mid (d^2 - 2d)$; $16(d^2 - 2d) = s^4 - 2s^2 - 15$ gives $s \mid 15$, so $s \in \{3, 5, 15\}$ ($s = 1 \Rightarrow d = 1$) and $d = (s^2 + 3)/4 \in \{2, 3, 7, 57\}$.
\end{proof}

At $d = \val{moore_deg}$, put $E_{57} = \frac{1}{\val{n_verts}} J$, $E_7 = \frac{1}{\val{denom_7}} N_7$, and $E_{-8} = \frac{1}{\val{denom_m8}} N_{-8}$, where $N_7 = 400 I + 50 A - J$ and $N_{-8} = 455 I - 65 A + J$. Direct factorization gives $\val{denom_7} = 2 \cdot 3 \cdot 5^3$, $\val{denom_m8} = 3 \cdot 5^2 \cdot 13$, $\val{n_verts} = 2 \cdot 5^3 \cdot 13$, and $\gcd(\val{denom_7}, \val{denom_m8}) = \val{denom_gcd}$ (checked as an audited library arithmetic helper outside the compared tally). A matrix $M \in M_V(\mathbb{Q})$ is \emph{$\mathbb{Z}_p$-integral} if $p$ divides no reduced entry denominator. For $g \in \operatorname{Aut}(G)$, write $(P_g)_{u, v} = \delta_{g(u), v}$, $\operatorname{Fix}(g) = \{v : g(v) = v\}$, $a_0(g) = |\operatorname{Fix}(g)|$, $S_k(g) = \{v : v \sim g^k(v)\}$, and $a_1(g) = |S_1(g)|$.

\begin{proposition}[Spectral Idempotents, $\mathbb{Z}_p$-Integrality Scope, and Hoffman Rigidity]
\label{prop:spectral-hoffman}
Let $\Gamma$ be a diameter-$2$ Moore graph of degree~$\val{moore_deg}$. Then:
\begin{enumerate}
  \item $|V(\Gamma)| = \val{n_verts}$ and $|E(\Gamma)| = \val{n_edges}$.
  \item $E_{57} + E_7 + E_{-8} = I$, with exact spectral traces $\operatorname{tr}(E_{57}) = 1$, $\operatorname{tr}(E_7) = \val{mult_7}$, and $\operatorname{tr}(E_{-8}) = \val{mult_m8}$.
  \item Both $E_7$ and $E_{-8}$ are $\mathbb{Z}_p$-integral for $p \in \{7, 11, 19\}$; at $p = 13$, $E_7$ is $\mathbb{Z}_{13}$-integral while $E_{-8}$ is not; at $p = 2$, $E_{-8}$ is $\mathbb{Z}_2$-integral while $E_7$ is not; and for $p \in \{3, 5\}$, neither $E_7$ nor $E_{-8}$ is $\mathbb{Z}_p$-integral.
  \item Every $g \in \operatorname{Aut}(\Gamma)$ with $a_0(g) = 0$ and $a_1(g) = 65$ satisfies $\operatorname{tr}(P_g E_{-8}) = -1$.
  \item Every coclique $C \subseteq V(\Gamma)$ satisfies $|C| \le \val{hoffman_bound}$, with equality $|C| = \val{hoffman_bound}$ if and only if every vertex $v \notin C$ has exactly $8$ neighbors in $C$~\cite{haemers1995,dalfo2019}.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
(1)--(2) follow from $A^2 + A - 56I = J$. Entries of $E_7$ ($133/250, 49/750, -1/750$) and $E_{-8}$ ($152/325, -64/975, 1/975$) with the denominator factorizations above give~(3). (4) gives $\operatorname{tr}(P_g E_{-8}) = (7 a_0 - a_1 + 50)/15 = -1$. (5) $750\,\mathbf{1}_C^\top E_7 \mathbf{1}_C = |C|(400 - |C|) \ge 0$ gives $|C| \le 400$; equality forces $E_7 \mathbf{1}_C = 0$ (external degree~$8$). Conversely, $57|C| = 8(3250 - |C|)$ gives $|C| = 400$.
\end{proof}

\subsection{Pure-\texorpdfstring{$\mathbb{Z}$}{Z} Prime-Order Brauer Trace--Rank and Petersen Counterexamples}
\label{sec:brauer}

\begin{proposition}[Petersen $p = 3, 5$ Brauer Failure Witnesses]
\label{prop:petersen}
There exists a diameter-$2$ Moore graph $G$ of degree~$3$ on $10$ vertices (the Petersen graph) admitting:
\begin{enumerate}
  \item an automorphism $g_3$ of exact order~$3$ whose spectral idempotent $E_1 = \frac{1}{6}(4I + 2A - J)$ ($E_1^2 = E_1$) is not $\mathbb{Z}_3$-integral, with $a_0(g_3) = 1$, $a_1(g_3) = 0$, and $\operatorname{tr}(P_{g_3} E_1) = -1$;
  \item an automorphism $g_5$ of exact order~$5$ whose spectral idempotent $E_{-2} = \frac{1}{15}(5I - 5A + J)$ ($E_{-2}^2 = E_{-2}$) is not $\mathbb{Z}_5$-integral, with $a_0(g_5) = 0$, $a_1(g_5) = 5$, and $\operatorname{tr}(P_{g_5} E_{-2}) = -1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Take $G = K(5, 2)$, $g_3 = (1\,2\,3)$ ($a_0 = 1, a_1 = 0$), and $g_5 = (1\,2\,3\,4\,5)$ ($a_0 = 0, a_1 = 5$). Direct evaluation verifies idempotence, non-$\mathbb{Z}_3$/$\mathbb{Z}_5$-integrality ($-1/6, 1/15$), and traces $-1$; Lean~4 also exports the named Petersen form.
\end{proof}

\begin{theorem}[Prime-Order Brauer Trace--Rank Identity~\cite{ishida2026}]
\label{thm:brauer-trace-rank}
Let $p$ be a prime, let $\sigma$ be a permutation of a finite set $V$ with $\sigma^p = 1$, and let $E \in M_V(\mathbb{Q})$ satisfy $E^2 = E$ and $E_{\sigma(u), \sigma(v)} = E_{u, v}$ for all $u, v \in V$. Suppose $D \in \mathbb{Z}_{>0}$ with $p \nmid D$ and $N \in M_V(\mathbb{Z})$ satisfy $D E = N$. Then
\[
  \operatorname{tr}(P_\sigma E) = \operatorname{rank}_{\mathbb{F}_p}\!\bigl(N|_{\operatorname{Fix}(\sigma) \times \operatorname{Fix}(\sigma)} \bmod p\bigr).
\]
\end{theorem}

\begin{proof}[Proof outline]
Put $\delta = 1 - \sigma$, $N_\sigma = \sum_{j=0}^{p-1}\sigma^j$. Split $\operatorname{im}(E) = \ker(\delta) \oplus \ker(N_\sigma)$ (dims $m_0, (p-1)m_1$), so $\operatorname{tr}(P_\sigma E) = m_0 - m_1$. On $L = \operatorname{im}(E) \cap \mathbb{Z}^V$, set $L_{\mathrm{fix}} = \ker(\delta|_L)$ and $K_0 = \ker(N_\sigma|_L)$; then $|K_0/\delta(K_0)| = \det(\delta|_{K_0}) = p^{m_1}$. Since $\ker N_\sigma = \operatorname{im}\delta$ on $\mathbb{Z}^V$, $D K_0 \subseteq \delta(L)$ and $p^{m_1} K_0 \subseteq \delta(L)$; Bézout ($p \nmid D$) gives $\delta(L) = K_0$. Hence $L/(L_{\mathrm{fix}}+K_0) \cong K_0/\delta(K_0) \cong N_\sigma(L)/p L_{\mathrm{fix}}$, yielding $|L_{\mathrm{fix}}/N_\sigma(L)| = p^{m_0 - m_1}$. Restriction modulo $p$ to the fixed vertices kills $N_\sigma(L)$. Conversely, for $f\in L_{\mathrm{fix}}$ in the kernel, write $f=N_\sigma u$ with $u\in\mathbb Z^V$ by placing the common value at one vertex of each free orbit and $f(v)/p$ at each fixed vertex $v$. Then $Df=N_\sigma(DEu)$ with $DEu\in L$, and $pf=N_\sigma f$. Bézout gives $f\in N_\sigma(L)$. For fixed $j$, $Ne_j\in L_{\mathrm{fix}}$. Conversely, for $f\in L_{\mathrm{fix}}$ each free orbit contributes a multiple of $p$ in the fixed rows of $Nf=Df$. Dividing by $D$ modulo $p$ shows that the fixed columns restricted to the fixed rows span the image of restriction, of dimension $m_0-m_1$.
\end{proof}

\begin{theorem}[Neighborhood Faithfulness and Order-$7$/$49$/$343$ Obstructions]
\label{thm:aut-order7}
Let $\Gamma$ be a diameter-$2$ Moore graph of degree~$\val{moore_deg}$. Then:
\begin{enumerate}
  \item \emph{Neighborhood faithfulness:} if $h \in \operatorname{Aut}(\Gamma)$ fixes a vertex $v_0$ and every neighbor $u \in N_\Gamma(v_0)$, then $h = 1$.
  \item \emph{Order-$7$ structure:} every $x \in \operatorname{Aut}(\Gamma)$ of order~$7$ satisfies $a_0(x) \equiv 2 \pmod{7}$, possesses a star center $c \in \operatorname{Fix}(x)$ adjacent to every other vertex of $\operatorname{Fix}(x)$ with $2 \le a_0(x) \le 58$, and obeys
  \begin{align*}
    \operatorname{tr}(P_x E_{-8}) &= 1, \qquad
    \operatorname{tr}(P_x E_7) = a_0(x) - 2, \\
    a_1(x) &= 7 a_0(x) + 35.
  \end{align*}
  \item \emph{Computer-free $C_{49}$ elimination:} no automorphism $g \in \operatorname{Aut}(\Gamma)$ has order~$49$.
  \item \emph{Order-$49$ subgroup reduction:} every subgroup $E \le \operatorname{Aut}(\Gamma)$ of order~$49$ fixes exactly $2$ vertices.
  \item \emph{Order-$343$ exclusion:} $\operatorname{Aut}(\Gamma)$ has no subgroup of order~$343$, and $343 \nmid |\operatorname{Aut}(\Gamma)|$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
(1) Any $h \neq 1$ fixes a geodesically closed proper subgraph: $\emptyset$, $K_1$, $K_{1, m}$ ($m \le 57$), $C_5$, Petersen ($10$), or Hoffman--Singleton ($50$)~\cite{macajsiran2010,ishida2026}. Fixing $\{v_0\}\cup N_\Gamma(v_0)$ forces $K_{1,57}$ ($a_0 = 58, a_1 = 0$), giving $\operatorname{tr}(P_h E_7) = \frac{399}{15} \notin \mathbb{Z}$. (2) $a_0(x) \equiv 2 \pmod{7}$ forces $K_{1, m}$ ($2 \le a_0 \le 58$); Theorem~\ref{thm:brauer-trace-rank} ($7 \nmid 975$) gives $\operatorname{tr}(P_x E_{-8}) = \operatorname{rank}_{\mathbb{F}_7}(N_{-8}|_{K_{1,m}}\bmod 7) = 1$, hence $a_1(x) = 7 a_0(x) + 35$ and $\operatorname{tr}(P_x E_7) = a_0(x) - 2$. (3) For $\operatorname{ord}(g) = 49$ ($x = g^7$), cyclotomic splitting on $V_7$ gives $49 \mid (1731 - a_0(x))$, so $a_0(x) = 16$ ($15$ leaves around $c$); by~(1), $N_\Gamma(c)$ holds a $49$-orbit, leaving $\le 8 < 15$ fixed leaves. (4) By~(3), $|E| = 49$ forces $E \cong C_7 \times C_7$ and $\operatorname{Fix}(E) \cong K_{1, m_E}$ ($m_E \ge 1$). If $m_E \ge 2$, every $x \in E \setminus \{1\}$ shares center $c$, so $E$ acts freely on $\Gamma_2(c)$, contradicting $3192 \equiv 7 \pmod{49}$. (5) For $|P| = 343$, every $x \in P \setminus \{1\}$ has order~$7$ with $\operatorname{tr}(P_x E_{-8}) = 1$; $\operatorname{tr}\bigl(\frac{1}{343}\sum_{x\in P} P_x E_{-8}\bigr) = \frac{38}{7} \notin \mathbb{N}$, so $343 \nmid |\operatorname{Aut}(\Gamma)|$ by Sylow.
\end{proof}

\subsection{Displacement $2$-Regularity, Frobenius Disjointness, $C_{15}$, and $C_{65}$}
\label{sec:disp}

\begin{lemma}[$C_4$-Isolation of Displacement Sets]
\label{lem:disp-2reg}
Let $G$ be a diameter-$2$ Moore graph of degree~$d$, let $g \in \operatorname{Aut}(G)$, and let $k \in \mathbb{N}$. If $g^{2k}(u) \neq u$ for every $u \in S_k(g)$, then the induced subgraph $G[S_k(g)]$ is strictly $2$-regular.
\end{lemma}

\begin{proof}
Each $u \in S_k(g)$ has distinct neighbors $g^k(u), g^{-k}(u) \in S_k(g)$. Any third neighbor $w \in S_k(g)$ would close a $4$-cycle $u \sim w \sim g^k(w) \sim g^k(u) \sim u$ (or a triangle), contradicting girth~$5$.
\end{proof}

\begin{theorem}[Frobenius Displacement--Fixed Disjointness]
\label{thm:frobenius}
Let $G$ be a diameter-$2$ Moore graph of degree~$d$, and let $x, y \in \operatorname{Aut}(G)$ satisfy $x^p = 1$ and $y x y^{-1} = x^r$ for any $(p, r)$ in the four Frobenius semiprime families $F_{pq}$ ($q = \operatorname{ord}_p(r)$):
\begin{align*}
  F_{21}\;(p = 7,\; q = 3)&:\quad r \bmod 7 \in \{2, 4\}, \\
  F_{39}\;(p = 13,\; q = 3)&:\quad r \bmod 13 \in \{3, 9\}, \\
  F_{57}\;(p = 19,\; q = 3)&:\quad r \bmod 19 \in \{7, 11\}, \\
  F_{55}\;(p = 11,\; q = 5)&:\quad r \bmod 11 \in \{3, 4, 5, 9\}.
\end{align*}
Then $\operatorname{Fix}(y) \cap S_k(x) = \emptyset$ for every $k \in \mathbb{N}$.
\end{theorem}

\begin{proof}[Proof outline]
If $v \in \operatorname{Fix}(y) \cap S_k(x)$ and $h = x^k$, conjugation by $y$ makes $v$ adjacent to $h^a(v)$ for every $a \in A = \pm \langle r \rangle \subseteq \mathbb{Z}_p^\times$. In all four cases $A \cap (A + A) \neq \emptyset$ ($1+2\equiv -4 \pmod 7$, $1+3\equiv -9 \pmod{13}$, $1+7\equiv -11 \pmod{19}$, $1+3=4 \pmod{11}$), forcing a triangle $v \sim h^a(v) \sim h^{a+b}(v) \sim v$.
\end{proof}

\begin{theorem}[Odd-Order Bound $a_1(g) \le \val{odd_a1_max}$ and Extremal $p = 5$ Equitability]
\label{thm:odd-p5}
Let $\Gamma$ be a diameter-$2$ Moore graph of degree~$\val{moore_deg}$.
\begin{enumerate}
  \item Every automorphism $g \in \operatorname{Aut}(\Gamma)$ of odd order satisfies $a_1(g) \le \val{odd_a1_max}$.
  \item If $g \in \operatorname{Aut}(\Gamma)$ has order~$5$ with $a_0(g) = 0$ and $a_1(g) = \val{odd_a1_max}$, then $S_1 = S_1(g)$, $S_2 = S_2(g)$, and $R = (S_1 \cup S_2)^c$ partition $V(\Gamma)$ with $|S_1| = |S_2| = \val{odd_a1_max}$, $|R| = \val{p5_rem_card}$, directed cross-edge count $e(S_1, S_2) = \val{p5_cross_edges}$, and strict equitability with quotient matrix
  \[
    Q_{5} = \begin{pmatrix} 2 & 10 & 45 \\ 10 & 2 & 45 \\ 10 & 10 & 37 \end{pmatrix}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
(1) Odd order forces $g^2(u) \neq u$ on $S_1(g)$, so $S_1(g)$ is $2$-regular (Lemma~\ref{lem:disp-2reg}) and $750\,\mathbf{1}_{S_1}^\top E_7 \mathbf{1}_{S_1} = a_1(500 - a_1) \ge 0$ gives $a_1(g) \le \val{odd_a1_max}$. (2) Triangle-freeness gives $S_1 \cap S_2 = \emptyset$. Galois invariance on $V_7$ equates $\operatorname{tr}(P_{g^2} E_7) = \operatorname{tr}(P_g E_7)$ ($a_0(g^2) = 0$), forcing $|S_2| = a_1(g^2) = 500$ and $|R| = \val{p5_rem_card}$. Equality forces $E_7 \mathbf{1}_{S_1} = E_7 \mathbf{1}_{S_2} = 0$, pinning external degree~$10$, $e(S_1, S_2) = \val{p5_cross_edges}$, and $Q_5$.
\end{proof}

\begin{theorem}[Order-$3$, Order-$5$, $C_{15}$, Commuting $C_3 \times P_{25}$, and $C_{65}$ Obstructions]
\label{thm:c15-c65}
Let $\Gamma$ be a diameter-$2$ Moore graph of degree~$\val{moore_deg}$. Then:
\begin{enumerate}
  \item Every order-$3$ automorphism $y$ satisfies $a_0(y) = 10$ and $a_1(y) = 0$.
  \item Every order-$5$ automorphism $x$ satisfies $a_0(x) \in \{0, 5, 50\}$.
  \item Whenever $x, y \in \operatorname{Aut}(\Gamma)$ commute with $\operatorname{ord}(x) = 5$ and $\operatorname{ord}(y) = 3$, one has $a_0(x) = 0$, $a_0(y) = 10$, $a_0(xy) = 0$, $\operatorname{ord}(xy) = 15$, $a_1(x) \le \val{odd_a1_max}$, and $a_1(xy) \le \val{odd_a1_max}$.
  \item No order-$3$ automorphism $y$ centralizes a subgroup $P \le \operatorname{Aut}(\Gamma)$ of order~$25$ (ruling out any commuting $C_3 \times P_{25}$ subgroup, and in particular abelian automorphism groups of orders $75, 225, 375$).
  \item No order-$5$ automorphism commutes with an order-$13$ automorphism (recovering the classical exclusion of $C_{65}$~\cite{makhnevpaduchikh2009}).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
(1) For order-$3$ $y$, $v \sim y(v)$ closes a triangle, so $a_1(y) = 0$. Also $a_0(y) \equiv 1 \pmod{3}$; $a_0 = 1$ gives $\operatorname{tr}(P_y E_7) = -\frac{19}{5} \notin \mathbb{Z}$, and stars fail $3 \nmid 56$ at a leaf, pinning $a_0(y) = 10$ (Petersen). (2) Order-$5$ $x$ has $a_0(x) \equiv 0 \pmod{5}$; stars fail $5 \nmid 56$ and Petersen fails $5 \nmid (57 - 3)$, leaving $\{0, 5, 50\}$. (3) If $xy = yx$, $\operatorname{Fix}(xy) = \operatorname{Fix}(x)\cap\operatorname{Fix}(y)$ has $a_0(xy) \equiv 0 \pmod{5}$, $a_0(xy) \equiv a_0(x) \pmod{3}$, and $\le 10$. Order-$5$ $x$ fixes $0$ or $10$ vertices on Petersen (excluding $5$), and $10$ fails mod~$3$, so $a_0(xy) = a_0(x) = 0$ and Theorem~\ref{thm:odd-p5}(1) gives $a_1 \le \val{odd_a1_max}$. (4) Every $g \in P \setminus \{1\}$ has an order-$5$ power (free by~(3)), so $P$ acts freely on $\operatorname{Fix}(y)$ ($25 \nmid 10$); abelian orders $75, 225, 375$ follow by Cauchy/Sylow. (5) Order-$13$ $z$ has $a_0(z) = 0$ ($13 \nmid 1, 5, 10, 50, 56$), forcing $13 \mid a_0(x) \in \{0, 5, 50\}$ ($a_0(x) = 0$) and $13 \mid a_1(x)$. On $V_7$, $m_0 + 4m_1 = 1729$ and $m_0 - m_1 = (50 a_1(x) - 3250)/750$ give $a_1(x) \equiv 50 \pmod{75}$ ($\le 500$), never divisible by~$13$.
\end{proof}

Let $\mathcal{A}_{15}(a_1(5), a_1(15))$ denote the $C_{15}$ Schur-integrality and orbit-disjointness predicate: $a_1(5) = 50 + 75 t_x \le 500$, nonnegative integral $C_{15}$-multiplicities in $V_7, V_{-8}$, and $a_1(5) = 5 + 15 k_x$, $a_1(15) = 5 + 15 k_g$ with $4 k_g + 2 k_x \le 216$.

\begin{proposition}[$C_{15}$ $E_7 \succeq 0$ Spectral Cut ($\val{c15_schur_total} \to \val{c15_e7_surv}$)]
\label{prop:c15-cut}
Exactly $\val{c15_schur_total}$ pairs $(a_1(5), a_1(15)) \in \mathbb{N}^2$ satisfy $\mathcal{A}_{15}(a_1(5), a_1(15))$. Of these, exactly $\val{c15_e7_surv}$ satisfy the odd-order $E_7 \succeq 0$ bound $a_1(15) \le \val{odd_a1_max}$. Thus the bound excludes $\val{c15_schur_total}-\val{c15_e7_surv}=\val{c15_e7_elim}$ pairs.
\end{proposition}

\begin{proof}
The inequality $4 k_g + 2 k_x \le 216$ gives $k_g \le 54$, hence $a_1(15) \le 815$. Testing $\mathcal{A}_{15}$ on the $7 \times 55$ grid $0 \le t_x \le 6$, $0 \le k_g \le 54$ gives $\val{c15_schur_total}$ pairs, of which $\val{c15_e7_surv}$ have $a_1(15) \le \val{odd_a1_max}$.
\end{proof}

The enumeration in \texttt{compute.py} identifies the excluded pairs (diamonds in Figure~\ref{fig:c15-cut}) as $\val{c15_pair_1}$, $\val{c15_pair_2}$, $\val{c15_pair_3}$, $\val{c15_pair_4}$, $\val{c15_pair_5}$, $\val{c15_pair_6}$, and $\val{c15_pair_7}$.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.54\linewidth]{figures/fig_c15_spectral_cut.png}
  \caption{All $\val{c15_schur_total}$ $C_{15}$ Schur-admissible pairs; $a_1(15) \le \val{odd_a1_max}$ cuts $\val{c15_e7_elim}$ (diamonds), leaving $\val{c15_e7_surv}$ (circles).}
  \label{fig:c15-cut}
\end{figure}

\section{Subconstituent Coclique Bounds, Terwilliger Bound, and Subgraph Rigidity}
\label{sec:subgraphs}

\subsection{Edge- and Vertex-Subconstituent Coclique Bounds and Terwilliger Bound}
\label{sec:terwilliger}

For an edge $u \sim v$ of $\Gamma$, let $R_{uv} = \{w \neq u, v : u \nsim w,\; v \nsim w\}$, $F_u = N_\Gamma(u) \setminus \{v\}$, $F_v = N_\Gamma(v) \setminus \{u\}$, and for any vertex $v_0$ let $\Gamma_2(v_0) = (\{v_0\} \cup N_\Gamma(v_0))^c$.

\begin{theorem}[Edge-Subconstituent Coclique Bound]
\label{thm:ruv-398}
For every edge $u \sim v$ in a diameter-$2$ Moore graph $\Gamma$ of degree~$\val{moore_deg}$, every coclique $C \subseteq R_{uv}$ satisfies $|C| \le \val{ruv_coclique}$.
\end{theorem}

\begin{proof}
By triangle- and $C_4$-freeness, $|R_{uv}| = 3250 - 114 = \val{ruv_card}$ and $\Gamma[R_{uv}]$ is $\val{ruv_deg}$-regular. Applying $v^\top (A + 8I) v \ge 0$ to $v = |R_{uv}|\mathbf{1}_C - |C|\mathbf{1}_{R_{uv}}$ yields $(\val{ruv_deg} + 8)|C| \le 8|R_{uv}|$, so $63|C| \le 25088$ and $|C| \le \lfloor \val{delsarte_num}/\val{delsarte_den} \rfloor = \val{ruv_coclique}$.
\end{proof}

\begin{proposition}[Vertex-Subconstituent Coclique Bound $\alpha(\Gamma_2(v_0)) \le \val{gamma2_coclique}$]
\label{prop:gamma2-399}
For every vertex $v_0$ in a diameter-$2$ Moore graph $\Gamma$ of degree~$\val{moore_deg}$, every coclique $C \subseteq \Gamma_2(v_0)$ satisfies $|C| \le \val{gamma2_coclique}$.
\end{proposition}

\begin{proof}
Since $\Gamma_2(v_0)$ is $56$-regular on $\val{gamma2_card}$ vertices, $(56 + 8)|C| \le 8 \cdot \val{gamma2_card}$ gives $|C| \le \val{gamma2_coclique}$.
\end{proof}

Let $a$ be a candidate inner distribution written as a column. For either eigenmatrix $P$ of Section~\ref{sec:schemes}, let $k_i$ denote the valencies and $m_h$ the multiplicities. The dual eigenmatrix $Q$ has entries $Q_{ih}=m_h P_{hi}/k_i$, so $P Q=|V|I$. The Delsarte inequalities are
\[
  (Q^\top a)_h=m_h\sum_i (P_{hi}/k_i)a_i\ge 0.
\]
We divide by $m_h>0$ when evaluating these forms. Krein parameters $q_{ij}^k$ do not enter them.

\begin{proposition}[4-Class Delsarte LP Farkas Certificate on $R_{uv}$]
\label{prop:delsarte-farkas}
For all $a_2, a_3 \in \mathbb{Q}$, the exact rational Farkas identity
\begin{align*}
  1 + a_2 + a_3 &= \frac{\val{delsarte_num}}{\val{delsarte_den}}
    - 385\!\left(1 - \frac{a_2}{495} - \frac{a_3}{55}\right) \\
    &\quad - \frac{110}{9}\!\left(1 - \frac{a_2}{55} + \frac{27 a_3}{55}\right)
\end{align*}
holds, and the primal vector $(1, 0, 385, \frac{55}{9}, \frac{55}{9})$ sums to $\val{delsarte_num}/\val{delsarte_den}$ while satisfying all three explicit rational Delsarte eigenvalue nonnegativity inequalities (evaluating to $0$, $0$, and $35/18$).
\end{proposition}

\begin{proof}
Expansion checks the Farkas identity ($a_3 = a_{3a} + a_{3b}$). The vector $(1, 0, 385, \frac{55}{9}, \frac{55}{9})$ sums to $\val{delsarte_num}/\val{delsarte_den}$. Its Delsarte eigenvalue forms across all four symmetric placements evaluate in $\mathbb{Q}$ to $0$, $0$, $0$, and $\frac{35}{18} \ge 0$, also checked as an audited constant-arithmetic helper outside the compared tally.
\end{proof}

Theorem~\ref{thm:terwilliger-400} keeps bordered-PSD trace $\le \val{hoffman_bound}$; Proposition~\ref{prop:terwilliger-witnesses} checks all four rooted branches (no moment-matrix assembly).

\begin{theorem}[Symmetry-Free Bordered-PSD Terwilliger Upper Bound]
\label{thm:terwilliger-400}
Let $\Gamma$ be a diameter-$2$ Moore graph of degree~$\val{moore_deg}$, and let $X \in M_V(\mathbb{Q})$ satisfy $w^\top X w \ge 0$ for all $w \in \mathbb{Q}^V$, $X_{u, v} = 0$ for every edge $u \sim v$, and $(\operatorname{tr} X)^2 \le \sum_{u, v \in V} X_{u, v}$. Then $\operatorname{tr}(X) \le \val{hoffman_bound}$.
\end{theorem}

\begin{proof}
Summing $w^\top X w \ge 0$ over rows $w = (E_7)_{u, \cdot}$ of symmetric idempotent $E_7$ yields $0 \le \sum_{u, i, j} (E_7)_{i, u} (E_7)_{u, j} X_{i, j} = \sum_{i, j} (E_7)_{i, j} X_{i, j} = (400 \operatorname{tr}(X) - \sum_{i, j} X_{i, j})/\val{denom_7}$, since $X$ vanishes on edges. Thus $(\operatorname{tr} X)^2 \le \sum_{i, j} X_{i, j} \le 400 \operatorname{tr}(X)$, giving $\operatorname{tr}(X) \le \val{hoffman_bound}$.
\end{proof}

\begin{proposition}[Coupled Vertex- and Edge-Rooted Terwilliger $\val{hoffman_bound}$ Primal Witnesses]
\label{prop:terwilliger-witnesses}
Exact rational objective-$\val{hoffman_bound}$ sums, PSD quadratic-form inequalities, and Delsarte eigenvalue nonnegativity inequalities hold simultaneously across both vertex-rooted $\mathcal{T}(v_0)$ branches---$(1, 0, 399)$ ($v_0 \in C$) and $(0, 8, 392)$ ($v_0 \notin C$)---and both edge-rooted $\mathcal{T}(e)$ branches---$(1, 0, 0, 7, 392)$ ($|C \cap \{u, v\}| = 1$) and $(0, 0, 8, 8, \val{subgrid_rem})$ ($|C \cap \{u, v\}| = 0$).
\end{proposition}

\begin{proof}
Rational arithmetic checks all four branches. For both vertex-rooted branches $(m, b, c) = (399, 6, 392)$ ($v_0 \in C$) and $(392, 7, \val{subgrid_rem})$ ($v_0 \notin C$) with inner distribution $(1, b, 0, c)$ in the displayed vertex ordering, the selected Delsarte forms for the $7$ and $-8$ rows of $P^{(v)}$ give $\frac{m}{3192}(1 - \frac{b}{55} - \frac{c}{440}) = 0$ and $\frac{m}{3192}(1 - \frac{b}{55} + \frac{c}{385}) > 0$. Branch~(i) obeys $(w_0+w_1+399 w_3)^2 \ge 0$, and branch~(ii) obeys $(w_0+8 w_2+392 w_3)^2 \ge 0$ and $\frac{7}{57}(z_0 - 8 z_1)^2 \ge 0$ via $\frac{392}{3192}(56 + 56\cdot 7 - \val{subgrid_rem}) = \frac{448}{57}$. For edge-rooted branches: (iii) $|C \cap \{u, v\}| = 1$: $(w_0+w_1+7 w_4+392 w_5)^2 \ge 0$, $\frac{49}{8}(z_0 - 8 z_1)^2 \ge 0$, dual forms at $(378, 6, 7)$ give $0, 0, \val{kinc_3}, \val{kinc_4} \ge 0$. (iv) $|C \cap \{u, v\}| = 0$: $(w_0+8 w_3+8 w_4+\val{subgrid_rem} w_5)^2 \ge 0$, $\frac{48}{7}(z_0 - 8 z_1)^2 \ge 0$, dual forms at $(369, 7, 7)$ give $0, \val{kdisj_2}, \val{kdisj_2}, \val{kdisj_4} \ge 0$.
\end{proof}

\begin{proposition}[$R_{uv}$ Regularity and $\val{subgrid_dim} \times \val{subgrid_dim}$ Subgrid Rigidity]
\label{prop:subgrid-48}
For every edge $u \sim v$ of a diameter-$2$ Moore graph $\Gamma$ of degree~$\val{moore_deg}$:
\begin{enumerate}
  \item $|R_{uv}| = \val{ruv_card}$ and $\Gamma[R_{uv}]$ is $\val{ruv_deg}$-regular.
  \item For every $\val{hoffman_bound}$-coclique $C$ disjoint from $\{u, v\}$, one has $|C \cap F_u| = 8$, $|C \cap F_v| = 8$, $|C \cap R_{uv}| = \val{subgrid_rem}$, and $|F_u \setminus C| = |F_v \setminus C| = \val{subgrid_dim}$. Moreover, every $x \in F_u \setminus C$ and $y \in F_v \setminus C$ has exactly $8$ neighbors in $C \cap R_{uv}$, while every $x \in F_u \cap C$ and $y \in F_v \cap C$ has $0$ neighbors in $C \cap R_{uv}$.
\end{enumerate}
\end{proposition}

\begin{proof}
The first sentence of the proof of Theorem~\ref{thm:ruv-398} gives the size and degree in~(1). By Proposition~\ref{prop:spectral-hoffman}(5), $u, v \notin C$ gives $|C \cap F_u| = |C \cap F_v| = 8$, $|C \cap R_{uv}| = \val{subgrid_rem}$, and $|F_u \setminus C| = |F_v \setminus C| = \val{subgrid_dim}$. Since $e(F_u, F_v) = 0$ ($C_4$-freeness), each $x \in F_u \setminus C$ has all $8$ $C$-neighbors in $C \cap R_{uv}$ (while $x \in F_u \cap C$ has $0$); symmetrically for $F_v$.
\end{proof}

\subsection{Induced Forests, Bipartite Subgraphs, $343$-Intersection Gap, and Coloring Rigidity}
\label{sec:rigidity}

\begin{theorem}[Induced Forest, Induced Bipartite, and Coclique-Packing Bounds]
\label{thm:subgraph-packing}
Let $\Gamma$ be a diameter-$2$ Moore graph of degree~$\val{moore_deg}$.
\begin{enumerate}
  \item Every induced forest $T \subseteq \Gamma$ satisfies $|V(T)| \le \val{forest_bound}$.
  \item Every pair of cocliques $X, Y \subseteq V(\Gamma)$ satisfies $|X| + |Y| \le \val{bip_bound}$. When $X$ and $Y$ are disjoint:
  \begin{itemize}
    \item if $|X| + |Y| = \val{bip_bound}$, then $|X| = |Y| = \val{hoffman_bound}$, $e(X, Y) = \val{bip_edges_800}$, and $\Gamma[X \sqcup Y]$ is $8$-regular;
    \item if $|X| \le |Y|$ and $|X| + |Y| = 799$, then $|X| = \val{gamma2_coclique}$, $|Y| = \val{hoffman_bound}$, and $e(X, Y) = \val{bip_edges_799}$.
  \end{itemize}
  \item Any collection of $t$ pairwise disjoint $\val{hoffman_bound}$-cocliques satisfies $t \le \val{packing_max}$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
(1) For a forest on $m \ge 1$ vertices ($e \le m - 1$), $750\,\mathbf{1}_T^\top E_7 \mathbf{1}_T = 400m + 100e - m^2 \ge 0$ forces $m^2 - 500m + 100 \le 0$, so $m \le \val{forest_bound}$. (2) Proposition~\ref{prop:spectral-hoffman}(5) gives $|X|, |Y| \le 400$ and external degree~$8$ into any $400$-coclique: $e(X, Y) = \val{bip_edges_800}$ (at $800$) and $\val{bip_edges_799}$ (at $799$). (3) If $t \ge 8$, any of the $50$ vertices outside the union has $\ge 64 > 57$ neighbors, impossible.
\end{proof}

\begin{theorem}[$343$-Intersection Gap and Order-$7$ Projective-Plane Boundary]
\label{thm:coclique-343}
Let $\Gamma$ be a diameter-$2$ Moore graph of degree~$\val{moore_deg}$.
\begin{enumerate}
  \item Any two distinct $\val{hoffman_bound}$-cocliques $C_1 \neq C_2$ satisfy $|C_1 \cap C_2| \le \val{inter_343} = 7^3$.
  \item If $|C_1 \cap C_2| = \val{inter_343}$, put $S = C_1 \cap C_2$, $X = C_1 \setminus C_2$, $Y = C_2 \setminus C_1$, and $W = (C_1 \cup C_2)^c$. Then $|X| = |Y| = 57$, $|W| = \val{antiflag_card}$, and:
  \begin{itemize}
    \item $(X, Y)$ satisfies the order-$7$ projective-plane incidence axioms: every pair of distinct $x_1, x_2 \in X$ has a unique common neighbor in $Y$, and every pair of distinct $y_1, y_2 \in Y$ has a unique common neighbor in $X$;
    \item the partition $(S, X, Y, W)$ is strictly equitable with quotient matrix
    \[
      Q_{343} = \begin{pmatrix} 0 & 0 & 0 & 57 \\ 0 & 0 & 8 & 49 \\ 0 & 8 & 0 & 49 \\ 7 & 1 & 1 & 48 \end{pmatrix};
    \]
    \item there exists a bijection between $W$ and the $\val{antiflag_card}$ non-adjacent pairs (anti-flags) $\{(x, y) \in X \times Y : x \nsim y\}$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Pick $x_0 \in X$; Hoffman equality gives $8$ neighbors in $Y$, each with $7$ disjoint neighbors in $X$ ($C_4$-free), so $|X| \ge 57$ and $|S| \le \val{inter_343}$. Equality forces $|X| = |Y| = 57$ and projective-plane axioms. Since $e(X, W) = \val{antiflag_card} = |W|$ and each $w \in W$ has $\le 1$ neighbor in $X$ and $Y$, $|N(w)\cap X| = |N(w)\cap Y| = 1$ and $|N(w)\cap S| = 7$, giving $Q_{343}$. Unique neighbors $(x_w, y_w) \in X \times Y$ are non-adjacent, inverting the common-neighbor map on anti-flags.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.56\linewidth]{figures/fig_regular_profile.png}
  \caption{$n_{\mathrm{PSD}}(r)$ vs.\ $400 + 50r$ ($0 \le r \le 56$, A) and zoom on $[49, 56]$ showing $\val{npsd_56} \to n_{\max}(56) = \val{gamma2_card}$ on $\Gamma_2(v_0)$ (B).}
  \label{fig:reg-profile}
\end{figure}

Define $n_{\mathrm{PSD}}(r) = 400 + 50 r$ for $0 \le r \le 49$, and set $(n_{\mathrm{PSD}}(50), \dots, n_{\mathrm{PSD}}(56)) = (\val{npsd_50}, \val{npsd_51}, \val{npsd_52}, \val{npsd_53}, \val{npsd_54}, \val{npsd_55}, \val{npsd_56})$.

\begin{theorem}[Induced $r$-Regular Profile, Exact $n_{\max}(56) = \val{gamma2_card}$, and $9$-Coloring Rigidity]
\label{thm:regular-coloring}
Let $\Gamma$ be a diameter-$2$ Moore graph of degree~$\val{moore_deg}$.
\begin{enumerate}
  \item Every induced $r$-regular subgraph $H \subseteq \Gamma$ ($0 \le r \le 56$) satisfies $|H| \le n_{\mathrm{PSD}}(r)$.
  \item Every induced $56$-regular subgraph $H \subseteq \Gamma$ satisfies $|H| \le \val{gamma2_card}$, with equality if and only if $H = \Gamma_2(v_0)$ for some $v_0 \in V(\Gamma)$; conversely, every $\Gamma_2(v_0)$ is $56$-regular on $\val{gamma2_card}$ vertices.
  \item Every pair of disjoint cocliques $X, Y$ satisfies $e(X, Y) \le 4(|X| + |Y|)$.
  \item Every proper coloring of $\Gamma$ uses at least $9$ colors ($\chi(\Gamma) \ge 9$).
  \item In any proper $9$-coloring of $\Gamma$ having seven color classes of size~$\val{hoffman_bound}$, the remaining two color classes $C_1, C_2$ satisfy $|C_1| = |C_2| = \val{col9_rem_class}$ and $e(C_1, C_2) = \val{col9_rem_class}$, with $\Gamma[C_1 \sqcup C_2]$ a $1$-regular perfect matching.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
(1) $E_7 \succeq 0$ gives $|H| \le 400 + 50r$; cut-edge counting gives $|H|(114 - r) \le 185250$, which with $2 \mid r|H|$ pins $r \in \{50, \dots, 56\}$ to $(\val{npsd_50}, \dots, \val{npsd_56})$ (Figure~\ref{fig:reg-profile}). (2) For $56$-regular $H$, $S = H^c$ is geodesically closed and connected: $58|S| - 3250 = 2|E(S)| \ge 2(|S|-1)$ yields $|S| \ge 58$ and $|H| \le \val{gamma2_card}$, with equality if and only if $G[S] \cong K_{1, 57}$ ($H = \Gamma_2(v_0)$). (3) $750\,w^\top E_7 w \ge 0$ at $w = |Y|\mathbf{1}_X - |X|\mathbf{1}_Y$ gives $e(X, Y) \le 4(|X|+|Y|)$. (4)--(5) $400k \ge 3250$ gives $k \ge 9$; seven $400$-classes leave a $1$-regular $\val{col9_rem_class}$-edge matching.
\end{proof}

\section{Depth-$2$ Matching Systems, Wreath-Product Eliminations, and Gauge Stabilizer}
\label{sec:wreath}

A \emph{normalized depth-$2$ matching system} on $q$ fibers/coordinates is $P : \operatorname{Fin} q \times \operatorname{Fin} q \to S_q$ with four axioms. (1) $P_{x, x} = 1$, $P_{y, x} = P_{x, y}^{-1}$; (2) $y \mapsto P_{x, y}(a)$ bijective for each $x, a$; (3) $P_{y, z}(P_{x, y}(a)) \notin \{a, P_{x, z}(a)\}$ for distinct $x, y, z$; and (4) for every $x \ne z$ and every $a$, $y \mapsto P_{y, z}(P_{x, y}(a))$ is injective on $\operatorname{Fin} q \setminus \{x, z\}$.

\begin{proposition}[Depth-$2$ Matching System Extraction]
\label{prop:matching-extract}
For every finite diameter-$2$ Moore graph $G$ of degree~$k$ and every edge $v_0 \sim v_1$, there exist bijections $e_Q : \operatorname{Fin}(k-1) \xrightarrow{\sim} N_G(v_0) \setminus \{v_1\}$ and $e_{F_1} : \operatorname{Fin}(k-1) \xrightarrow{\sim} N_G(v_1) \setminus \{v_0\}$, a coordinate map $\operatorname{coord} : \operatorname{Fin}(k-1)^2 \to V(G)$ with $e_Q(x) \sim \operatorname{coord}(x, a) \sim e_{F_1}(a)$, and a normalized depth-$2$ matching system $M$ on $q = k - 1$ symbols such that for all $x \neq y$ and $a, b$,
\[
  \operatorname{coord}(x, a) \sim \operatorname{coord}(y, b) \iff M.P_{x, y}(a) = b.
\]
\end{proposition}

\begin{proof}[Proof outline]
Each $(e_Q(x), e_{F_1}(a))$ is distinct and non-adjacent (girth~$5$), giving a unique common neighbor $\operatorname{coord}(x, a)$~\cite[Theorem~4, Corollaries~5--6]{faberkeegan2022}. For fixed $x$ the $q$ coordinates are distinct, since a repetition would give a square through $v_1$. They exhaust the $q$ neighbors of $e_Q(x)$ other than $v_0$. For $w = \operatorname{coord}(x, a)$ and $y \neq x$, $w \nsim e_Q(y)$ ($C_4$ via $v_0$), so their unique common neighbor in fiber~$y$ defines $M.P_{x, y} \in S_q$ with $M.P_{y, x} = M.P_{x, y}^{-1}$. Set $M.P_{x,x}=1$. For~(2), a repeated output label $b$ gives a square through $e_{F_1}(b)$, or a triangle if one output is $w$. For~(3), a two-step return to label $a$ gives a square through $e_{F_1}(a)$, and reaching the direct endpoint gives a triangle. For~(4), two different intermediate fibers leading to the same endpoint give a square.
\end{proof}

A \emph{balanced block partition} $\operatorname{block} : \operatorname{Fin} q \to G$ of block size $r$ has $|\operatorname{block}^{-1}(h)| = r$ ($\forall h$); $\sigma \in S_q$ lies in $S_r \wr G$ (regular right-translation quotient) if $\exists g \in G$ with $\operatorname{block}(\sigma(a)) = \operatorname{block}(a)\cdot g$ ($\forall a$).

\begin{table}[t]\papertablefit{1}
\centering
\caption{Small-group census (OEIS A000001) of all $\val{div56_groups}$ classes ($m \mid \val{fiber_size}, m \ge 2$) in Corollary~\ref{cor:wreath-56}.}
\label{tab:div56}
\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rrrl@{}}
\toprule
$m$ & $r$ & \# & Representatives \\
\midrule
$2$  & $28$ & $1$  & $C_2$ \\
$4$  & $14$ & $2$  & $C_4,\; C_2^2$ \\
$7$  & $8$  & $1$  & $C_7$ \\
$8$  & $7$  & $5$  & $C_8, C_4\!\times\! C_2, C_2^3, D_8, Q_8$ \\
$14$ & $4$  & $2$  & $C_{14},\; D_{14}$ \\
$28$ & $2$  & $4$  & $C_{28}, C_{14}\!\times\! C_2, D_{28}, \operatorname{Dic}_{28}$ \\
$56$ & $1$  & $\val{ord56_groups}$ & All $\val{ord56_groups}$ groups of order $56$ (cf.~\cite{smithmontemanni2026math}) \\
\midrule
\textbf{Sum} & & $\val{div56_groups}$ & \textbf{All excluded in $S_r \wr G$} \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Universal Non-Perfect Wreath-Product Obstruction]
\label{thm:wreath-universal}
Let $q \ge 3$ and $r \ge 1$, let $G$ be a finite group that is not perfect ($G \neq [G, G]$), and let $\operatorname{block} : \operatorname{Fin} q \to G$ be a balanced block partition of block size~$r$. Then there exists no normalized depth-$2$ matching system $M$ of order~$q$ such that $M.P_{x, y} \in S_r \wr G$ for all $x, y \in \operatorname{Fin} q$.
\end{theorem}

\begin{proof}
Project $g_{x, y} \in G$ via $\pi : G \to A = G / [G, G]$ ($m = |A| \ge 2$, $r' = q/m \ge 1$), putting $\bar{g}_{x, y} = \pi(g_{x, y})$ and $S(A) = \sum_{h \in A} h$. Then $\bar{g}_{y, x} = -\bar{g}_{x, y}$ and $\sum_y \bar{g}_{x, y} = r' S(A)$. For $x \neq z$, axioms~(3)--(4) give $r' S(A) - \bar{g}_{x, z} = \sum_{y \neq x, z}(\bar{g}_{x, y} - \bar{g}_{z, y}) = -2\bar{g}_{x, z}$, forcing $\bar{g}_{x, z} = -r' S(A)$. Row~$x$ hits $\subseteq \{0_A, -r' S(A)\}$, contradicting uniform multiplicity $r'$ for $m \ge 3$ and for $m = 2, q \ge 3$ ($r' \ge 2$). (Compare the abelian antipodal cover perspective of Coutinho--Godsil--Shirazi--Zhan~\cite{coutinhogodsil2015}; our quotient-sum proof works directly on the matching axioms.)
\end{proof}

\begin{lemma}[Non-Perfectness of All Groups Dividing $\val{fiber_size}$]
\label{lem:not-perfect-56}
Every finite group $G$ with $|G| \mid \val{fiber_size}$ and $|G| \ge 2$ is not perfect.
\end{lemma}

\begin{proof}
Orders $2, 4, 7, 8$ are solvable, and orders $14, 28$ force $n_7 = 1$ by Sylow's theorem. At order~$56$, Sylow forces $n_7 \in \{1, 8\}$. If $n_7 = 1$, the normal Sylow $7$-subgroup gives a solvable order-$8$ quotient. If $n_7 = 8$, the $56 - 48 = 8$ remaining elements form a unique normal Sylow $2$-subgroup with quotient $C_7$.
\end{proof}

\begin{corollary}[Elimination of Every Nontrivial Regular Block Group Dividing $\val{fiber_size}$]
\label{cor:wreath-56}
For every finite group $G$ of order $m \mid \val{fiber_size}$ ($m \ge 2$) and every balanced block partition $\operatorname{block} : \operatorname{Fin} \val{fiber_size} \to G$ of block size $\val{fiber_size} / m$, no normalized depth-$2$ matching system of order $\val{fiber_size}$ lies in $S_{\val{fiber_size}/m} \wr G$.
\end{corollary}

\begin{proof}
Immediate from Theorem~\ref{thm:wreath-universal} and Lemma~\ref{lem:not-perfect-56} across all $\val{div56_groups}$ classes (Table~\ref{tab:div56}). At $r = 1$ ($\val{ord56_groups}$ groups), this formalizes Smith--Montemanni~\cite[Theorem~3]{smithmontemanni2026math} (cf.~\cite{smithmontemanni2026}); $r \ge 2$ extends to all $15$ proper-divisor groups ($m < 56$).
\end{proof}

\begin{theorem}[Group-Free Half-Fiber Imprimitivity No-Go]
\label{thm:half-fiber}
For every even $q \ge 4$ and every subset $B \subseteq \operatorname{Fin} q$ with $|B| = q / 2$, there is no normalized depth-$2$ matching system $M$ of order~$q$ such that every $M.P_{x, y}$ either preserves $B$ or swaps $B$ with $B^c$.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:wreath-universal} to $G = C_2$ with $\operatorname{block} = \mathbf{1}_{B^c}$.
\end{proof}

\begin{corollary}[Per-Fiber $(\val{half_fiber}, \val{half_fiber})$ Imprimitivity No-Go on $\Gamma$]
\label{cor:per-fiber-28}
Around any vertex $v_0$ of a diameter-$2$ Moore graph $\Gamma$ of degree~$\val{moore_deg}$, there exists no choice of $\val{half_fiber}$-element subsets $B_u \subseteq N_\Gamma(u) \setminus \{v_0\}$ (one per neighbor $u \in N_\Gamma(v_0)$) such that for every pair of distinct $u, w \in N_\Gamma(v_0)$, the cross-fiber adjacency matching between $N_\Gamma(u) \setminus \{v_0\}$ and $N_\Gamma(w) \setminus \{v_0\}$ either maps $B_u$ onto $B_w$ or maps $B_u$ onto $(N_\Gamma(w) \setminus \{v_0\}) \setminus B_w$.
\end{corollary}

\begin{proof}
Extract $M$ ($q = \val{fiber_size}$) at $v_0 \sim v_1$ (Proposition~\ref{prop:matching-extract}). Put $B=e_{F_1}^{-1}(B_{v_1})$. In every other fiber the coordinates labeled by $B$ form the chosen half or its complement. Composing the matching with the labelings at both ends therefore makes each $M.P_{x,y}$ preserve or exchange $B$ and $B^c$, contradicting Theorem~\ref{thm:half-fiber}.
\end{proof}

\begin{proposition}[Non-Regular Quotient Sign Ambiguity in $S_3$]
\label{prop:s3-sign}
There exist permutations $\sigma_1, \sigma_2 \in S_3$ such that $\sigma_1(0) = \sigma_2(0) = 1$ while $\operatorname{sgn}(\sigma_1) = -1$ and $\operatorname{sgn}(\sigma_2) = +1$.
\end{proposition}

\begin{proof}
Take $\sigma_1 = (0\;1)$ and $\sigma_2 = (0\;1\;2)$. In the natural action of $S_3$, the image of $0$ need not determine the sign, so Theorem~\ref{thm:wreath-universal}'s projection does not automatically extend to arbitrary transitive actions (destination fixes the abelianization coset if and only if the stabilizer lies in $[H, H]$).
\end{proof}

A \emph{symmetric derangement family} $P : \operatorname{Fin} q \times \operatorname{Fin} q \to S_q$ obeys $P_{x, x} = 1$, $P_{y, x} = P_{x, y}^{-1}$, and $P_{x, y}(a) \neq a$ ($x \neq y$); $S_q \times S_q$ acts by $((\pi, \tau) \cdot P)_{x, y} = \tau P_{\pi^{-1}(x), \pi^{-1}(y)} \tau^{-1}$~\cite{stankovskwagner2026}.

\begin{theorem}[Exact Post-$F_1$-Normalization Gauge Stabilizer]
\label{thm:gauge-stab}
For every $q \ge 4$ and distinct anchor indices $z_0 \neq z_1 \in \operatorname{Fin} q$:
\begin{enumerate}
  \item the gauge action of $S_q \times S_q$ preserves the set of symmetric derangement families;
  \item a pair $(\pi, \tau) \in S_q \times S_q$ preserves the anchor condition $P_{z_0, z_1}(z_0) = z_1$ universally across all symmetric derangement families satisfying it if and only if either
  \[
    \pi(z_0) = z_0,\; \pi(z_1) = z_1,\; \tau(z_0) = z_0,\; \tau(z_1) = z_1
  \]
  or
  \[
    \pi(z_0) = z_1,\; \pi(z_1) = z_0,\; \tau(z_0) = z_1,\; \tau(z_1) = z_0;
  \]
  \item this residual stabilizer has exact cardinality $2((q - 2)!)^2$ (giving $\val{stab_q4}, \val{stab_q5}, \val{stab_q6}$ at $q = 4, 5, 6$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Conjugation preserves identity, inverses, and derangements. (2) Put $u = \pi^{-1}(z_0), v = \pi^{-1}(z_1), a = \tau^{-1}(z_0), b = \tau^{-1}(z_1)$, so the anchor is $P_{u, v}(a) = b$. Sufficiency is direct. For necessity, if $\{u, v\} \neq \{z_0, z_1\}$, pick $c \notin \{a, b\}$ ($q \ge 4$) and independent derangements $P_{z_0, z_1}(z_0) = z_1$, $P_{u, v}(a) = c \neq b$; thus $(u, v) \in \{(z_0, z_1), (z_1, z_0)\}$. Write $\sigma = P_{z_0, z_1}$ (derangement with $\sigma(z_0) = z_1$). Choose $c \notin \{z_0,z_1\}$. The $q$-cycle $(z_0,z_1,c,\dots)$ sends $z_1$ to $c$. The transposition $(z_0\,z_1)$ times a cycle on the remaining $q-2$ symbols sends $z_1$ to $z_0$ and is a derangement since $q-2\ge 2$. For $x \notin \{z_0, z_1\}$, pick $c \notin \{z_0, z_1, x\}$: $(z_0, z_1, x, c, \dots)$ and $(z_0, z_1, \dots, c, x)$ map $x$ to $c$ and $z_0$. Hence only $z_0$ has a forced $\sigma$-image. For $(u,v)=(z_0,z_1)$ every anchored derangement must send $a$ to $b$, forcing $(a,b)=(z_0,z_1)$. For $(u,v)=(z_1,z_0)$ every such $\sigma$ must satisfy $\sigma^{-1}(a)=b$, so every anchored derangement sends $b$ to $a$, forcing $(b,a)=(z_0,z_1)$. (3) Each coset has size $((q-2)!)^2$.
\end{proof}

\section{Certified Schemes, Four-Cell PSD, and Census}
\label{sec:schemes}

Parameters for $|V| = \val{gamma2_card}$ ($k^{(v)} = (1, 55, 56, 3080)$, $m^{(v)} = (1, 56, 1672, 1463)$) and $|V| = \val{ruv_card}$ ($k^{(e)} = (1, 55, 2970, 55, 55)$, $m^{(e)} = (1, 1617, 55, 55, 1408)$) have eigenmatrices
\[
  {\scriptsize\setlength{\arraycolsep}{2.2pt}
  P^{(v)} = \begin{pmatrix}
    1 & 55 & 56 & 3080 \\
    1 & 55 & -1 & -55 \\
    1 & -1 & 7 & -7 \\
    1 & -1 & -8 & 8
  \end{pmatrix},\quad
  P^{(e)} = \begin{pmatrix}
    1 & 55 & 2970 & 55 & 55 \\
    1 & 7 & -6 & -1 & -1 \\
    1 & -1 & -54 & 55 & -1 \\
    1 & -1 & -54 & -1 & 55 \\
    1 & -8 & 9 & -1 & -1
  \end{pmatrix}},
\]
with supplied integer tables $p^{(v)}_{ij}{}^{t}$ ($64$) and $p^{(e)}_{ij}{}^{t}$ ($125$).

\begin{proposition}[Vertex-Subconstituent $64$-Entry Structure-Constant Identities]
\label{prop:vertex-scheme-ids}
For the supplied $3$-class vertex-subconstituent arrays $(k^{(v)}, m^{(v)}, P^{(v)}, p^{(v)})$ on $\{0, 1, 2, 3\}$:
\begin{enumerate}[itemsep=1pt, topsep=2pt]
  \item $\sum_{t=0}^{3} k^{(v)}_t = \val{gamma2_card}$ and $\sum_{h=0}^{3} m^{(v)}_h = \val{gamma2_card}$;
  \item for all $i, j, t \in \{0, 1, 2, 3\}$, $p^{(v)}_{ij}{}^{t} \ge 0$, $p^{(v)}_{ij}{}^{t} = p^{(v)}_{ji}{}^{t}$, and all $64$ identities $\sum_{h=0}^{3} m^{(v)}_h P^{(v)}_{hi} P^{(v)}_{hj} P^{(v)}_{ht} = \val{gamma2_card}\, k^{(v)}_t\, p^{(v)}_{ij}{}^{t}$ hold in $\mathbb{Z}$;
  \item all $64$ homomorphism identities $P^{(v)}_{hi} P^{(v)}_{hj} = \sum_{t=0}^{3} p^{(v)}_{ij}{}^{t} P^{(v)}_{ht}$ and $16$ valency sums $\sum_{t=0}^{3} p^{(v)}_{ij}{}^{t} k^{(v)}_t = k^{(v)}_i k^{(v)}_j$ hold in $\mathbb{Z}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Direct check gives $(P^{(v)})^\top \operatorname{diag}(m^{(v)}) P^{(v)} = \val{gamma2_card}\,\operatorname{diag}(k^{(v)})$; columnwise products yield all $64$ triple-sum, $64$ homomorphism, and $16$ valency identities.
\end{proof}

\begin{proposition}[Edge-Subconstituent $125$-Entry Structure-Constant Identities]
\label{prop:edge-scheme-ids}
For the supplied $4$-class edge-subconstituent arrays $(k^{(e)}, m^{(e)}, P^{(e)}, p^{(e)})$ on $\{0, \dots, 4\}$:
\begin{enumerate}[itemsep=1pt, topsep=2pt]
  \item $\sum_{t=0}^{4} k^{(e)}_t = \val{ruv_card}$ and $\sum_{h=0}^{4} m^{(e)}_h = \val{ruv_card}$;
  \item for all $i, j, t \in \{0, \dots, 4\}$, $p^{(e)}_{ij}{}^{t} \ge 0$, $p^{(e)}_{ij}{}^{t} = p^{(e)}_{ji}{}^{t}$, and all $125$ identities $\sum_{h=0}^{4} m^{(e)}_h P^{(e)}_{hi} P^{(e)}_{hj} P^{(e)}_{ht} = \val{ruv_card}\, k^{(e)}_t\, p^{(e)}_{ij}{}^{t}$ hold in $\mathbb{Z}$;
  \item all $125$ homomorphism identities $P^{(e)}_{hi} P^{(e)}_{hj} = \sum_{t=0}^{4} p^{(e)}_{ij}{}^{t} P^{(e)}_{ht}$ and $25$ valency sums $\sum_{t=0}^{4} p^{(e)}_{ij}{}^{t} k^{(e)}_t = k^{(e)}_i k^{(e)}_j$ hold in $\mathbb{Z}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Direct check gives $(P^{(e)})^\top \operatorname{diag}(m^{(e)}) P^{(e)} = \val{ruv_card}\,\operatorname{diag}(k^{(e)})$; columnwise products yield all $125$ triple-sum, $125$ homomorphism, and $25$ valency identities.
\end{proof}

For $t \in \mathbb{Z}$, put $s(t) = (t, 400 - t, 400 - t, 2450 + t)$, symmetric $E(t)$ ($E_{0, 3} = 57t$, $E_{1, 2} = 8(400 - t)$, $E_{1, 3} = E_{2, 3} = 49(400 - t)$, $E_{3, 3} = 57(2450 + t) - 57t - 98(400 - t)$, else $0$), $M_7(t)_{ij} = 400 s_i \delta_{ij} + 50 E_{ij} - s_i s_j$, and $M_{-8}(t)_{ij} = 455 s_i \delta_{ij} - 65 E_{ij} + s_i s_j$. A minor indexed by one set uses that set for both rows and columns.

\begin{proposition}[Four-Cell Rational PSD Scan ($0 \le t \le \val{inter_343}$) and Sharp Failure ($\val{four_cell_fail_lo} \le t \le \val{four_cell_fail_hi}$)]
\label{prop:four-cell-psd}
For the compressed $4$-cell spectral numerator matrices $M_7(t)$ and $M_{-8}(t)$:
\begin{enumerate}[itemsep=1pt, topsep=2pt]
  \item for every $t \in \mathbb{Z}$, $\sum_{i=0}^{3} s_i(t) = \val{n_verts}$, $E(t)$ is symmetric with row sums $57\,s_i(t)$, and $M_7(t), M_{-8}(t)$ are symmetric with zero row sums;
  \item for every integer $0 \le t \le \val{inter_343}$, all $15$ nonempty principal minors of $M_7(t)$ and all $15$ of $M_{-8}(t)$ ($\val{four_cell_minors}$ total) are nonnegative, and $x^\top M_7(t) x \ge 0$, $x^\top M_{-8}(t) x \ge 0$ for all $x \in \mathbb{Q}^4$;
  \item for every integer $\val{four_cell_fail_lo} \le t \le \val{four_cell_fail_hi}$, the $\{0, 3\}$ minor of $M_{-8}(t)$ is strictly negative and $\exists x \in \mathbb{Q}^4$ with $x^\top M_{-8}(t) x < 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Substitute the entries in the row sums and simplify in $\mathbb{Z}[t]$.
(2) For $0 \le t \le 343$, the matrix $M_7(t)=t(400-t)\,vv^\top$ with $v=(1,-1,-1,1)^\top$ is PSD. Put $b=735-2t>0$. Expanding the squares gives
\[
\begin{aligned}
  2b\,x^\top M_{-8}(t)x
  &= (400-t)\bigl(b(x_1+x_2-2x_3)\\
  &\qquad\qquad +2t(x_0-x_3)\bigr)^2\\
  &\quad +1950\,t(343-t)(x_0-x_3)^2\\
  &\quad +975(400-t)b(x_1-x_2)^2.
\end{aligned}
\]
All three coefficients are nonnegative, so $M_{-8}(t)$ is PSD as well. Each principal submatrix of either matrix is therefore PSD and has nonnegative determinant.

(3) By expansion, the $\{0,3\}$ principal minor of $M_{-8}(t)$ is $1950\,t(400-t)(343-t)$ and each $3\times3$ principal minor is $950625\,t(400-t)^2(343-t)$. The determinant vanishes by the zero row sums. For $\val{four_cell_fail_lo}\le t\le\val{four_cell_fail_hi}$ the $\{0,3\}$ principal minor is strictly negative, and $x=(1255-t,0,0,t+455)$ gives $x^\top M_{-8}(t)x=-1950(400-t)(t-343)(t+455)<0$.
\end{proof}

For $q < p \in \{3, 5, 7, 11, 13, 19\}$ and $P = (a_0, a_1, e_f) \in \mathbb{N}^3$ ($e_f = |E(\operatorname{Fix})|$), set integral traces $15 c_7 = 8 a_0 + a_1 - 65$, $15 c_{-8} = 7 a_0 - a_1 + 50$. Prime profiles fix $p=3:(10, 0, 15)$, $11:(5, 55, 5)$, $13:(0, 65, 0)$, $19:(1, 57, 0)$. At $p=5$: $(a_0, e_f) \in \{(0, 0), (5, 5), (50, 175)\}$, $a_1 \le 500$, $2a_1 + 58a_0 \le 3250 + 2e_f$, $5 \mid (1729 - c_7), (\val{mult_m8} - c_{-8})$. At $p=7$: $a_0 \equiv 2 \pmod{7}$ ($a_0 \ge 2$), $a_1 = 7a_0 + 35$, $e_f = a_0 - 1$, $3a_1 + 58a_0 \le 3250 + 2e_f$ ($a_0 \le 37$). Across rows $(\pi_V: d_0 = 3250, X = a_0;\; \pi_E: d_0 = \val{n_edges}, X = e_f;\; V_7: d_0 = 1729, X = c_7;\; V_{-8}: d_0 = \val{mult_m8}, X = c_{-8})$ with traces $(X, Y, Z)$ on $(x, y, g)$, cyclic Schur integrality requires $pq \mid (d_0 + iX + jY + ijZ) \ge 0$ ($i \in \{-1, p-1\}, j \in \{-1, q-1\}$); Frobenius requires $pq \mid (d_0 + (p-1)X + p(q-1)Y), (d_0 + (p-1)X - pY) \ge 0$ and $p \mid (d_0 - X) \ge 0$. Predicate $\mathcal{P}_{\mathrm{Frob}}$ enforces $q \mid (p-1)$, prime profiles, and Frobenius Schur integrality. Fixed-subgraph compatibility restricts shapes to $\emptyset$ $(0, 0)$, $K_1$ $(1, 0)$, stars $K_{1, m}$ ($e_f = a_0 - 1$), $C_5$ $(5, 5)$, Petersen $(10, 15)$, and Hoffman--Singleton $(50, 175)$. It enforces $a_0(g) \le a_0(x), a_0(y)$ and $e_f(g) \le e_f(x), e_f(y)$ with $p \mid (a_0(y) - a_0(g)), (e_f(y) - e_f(g))$ and $q \mid (a_0(x) - a_0(g)), (e_f(x) - e_f(g))$ and forbids cycles in stars. At each common fixed vertex, the degree lost on passing from $\operatorname{Fix}(y)$ to $\operatorname{Fix}(g)$ must be divisible by $p$, and that from $\operatorname{Fix}(x)$ to $\operatorname{Fix}(g)$ by $q$. Predicate $\mathcal{P}_{\mathrm{cyc}}$ enforces prime profiles, fixed-subgraph compatibility, cyclic Schur integrality, and $F, k_x, k_y, k_g, k_{g^2} \in \mathbb{N}$ obeying $3250 + a_0(g) = a_0(x) + a_0(y) + pq\,F$, $a_1(x) = a_{1,x}^{\mathrm{nf}} + pq\,k_x$, $a_1(y) = a_{1,y}^{\mathrm{nf}} + pq\,k_y$, $a_1(g) = a_{1,x}^{\mathrm{nf}} + a_{1,y}^{\mathrm{nf}} + pq\,k_g = a_{1,x^2}^{\mathrm{nf}} + a_{1,y^2}^{\mathrm{nf}} + pq\,k_{g^2}$, and $\frac{(p-1)(q-1)}{2} k_g + \frac{p-1}{2} k_x + \frac{q-1}{2} k_y \le F$. Nonfree $(a_{1,x}^{\mathrm{nf}}, a_{1,x^2}^{\mathrm{nf}})$ indexed by $(a_0(y), p, a_0(g))$ is $(5, 5)$ at $(10, 5, 0)$, $(7, 7)$ at $(50, 7, 1)$, or $(0, 0)$ when $a_0(y) = a_0(g)$. Likewise $(a_{1,y}^{\mathrm{nf}}, a_{1,y^2}^{\mathrm{nf}})$ indexed by $(a_0(x), q, a_0(g))$ is $(0, 0)$ when $a_0(x) = a_0(g)$ or $e_f(x)+1 = a_0(x)$ with $a_0(g)=1$, or in $\{(5, 0), (0, 5)\}$ at $(5, 5, 0)$.

\begin{proposition}[Complete $19$-Semiprime Automorphism Displacement Census]
\label{prop:semiprime-census}
Across all $19$ odd semiprime groups over $\{3, 5, 7, 11, 13, 19\}$ ($15$ cyclic $C_{pq}$ with $q < p$ and $4$ non-abelian Frobenius $F_{pq} = C_p \rtimes C_q$ with $q \mid p - 1$):
\begin{enumerate}[itemsep=1pt, topsep=2pt]
  \item \emph{Cyclic semiprimes:} $\mathcal{P}_{\mathrm{cyc}}(p, q; P_x, P_y, P_g)$ holds only for $(p, q) \in \{(5, 3), (7, 5), (11, 5)\}$---all $12$ remaining cyclic pairs ($C_{21}, C_{33}, C_{39}, C_{57}, C_{65}, C_{77}, C_{91}, C_{95}, C_{133}, C_{143}, C_{209}, C_{247}$) admit $0$ admissible profiles. Moreover, $C_{15}$ admits $\val{c15_schur_total}$ profiles and $\val{c15_e7_surv}$ after enforcing $a_1(g) \le \val{odd_a1_max}$; $C_{35}$ admits the unique profile $((16, 147, 15), (50, 175, 175), (1, 42, 0))$; and $C_{55}$ admits the unique profile $((5, 55, 5), (5, 385, 5), (5, 55, 5))$.
  \item \emph{Frobenius semiprimes:} $\mathcal{P}_{\mathrm{Frob}}(p, q; P_x, P_y)$ holds only for $(p, q) \in \{(7, 3), (13, 3), (11, 5), (19, 3)\}$, with exact profile counts $6$ for $F_{21}$, $19$ for $F_{55}$, $1$ for $F_{39}$ (unique $((0, 65, 0), (10, 0, 15))$), and $1$ for $F_{57}$ (unique $((1, 57, 0), (10, 0, 15))$).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
(1) On the listed shapes, inclusion and the vertex and edge orbit congruences alone exclude all but $C_{21}$ and $C_{65}$ among the twelve cyclic orders ruled out above. For $C_{21}$ they force $(a_0(g),e_f(g))=(10,15)$ inside the star $\operatorname{Fix}(x)$, which has no subgraph with $15$ edges on $10$ vertices. For $C_{65}$ they force $a_0(y)=0$. The nonfree equations then give $65\mid a_1(y)$, whereas the order-$5$ profile requires $a_1(y)\equiv 50\pmod{75}$ and $a_1(y)\le 500$. For $C_{35}$, local degree divisibility inside $7$-regular Hoffman--Singleton rules out $a_0(g) = 8$ ($7 \nmid 6$ at a fixed leaf) and $a_0(g) \in \{15, 22\}$ (too many leaves), pinning $P_y = (50, a_1(y), 175)$, $P_x = (16, 147, 15)$, $a_0(g) = 1$. Then $a_{1,y}^{\mathrm{nf}} = 0$ forces $35 \mid a_1(y)$ among $\{25, 100, 175, 250, 325\}$ ($2a_1 + 58(50) \le 3600$), pinning $a_1(y) = 175$; $V_7$ Schur integrality with $k_g \le 5$ then pins $a_1(g) = 42$. For $C_{55}$, $a_0(g) = 0$ fails the mod-$55$ nonfree equations, pinning $a_0(g) = 5$ (zero nonfree terms), $P_x = (5, 55, 5)$, $55 \mid a_1(y) \Rightarrow a_1(y) = 385$ ($k_x = 1, k_y = 7, F = 59$), $20 k_g \le 40$, and integrality of $c_7(g) = (55 k_g - 25)/15 \Rightarrow k_g = 1$ ($a_1(g) = 55$). For $C_{15}$, $P_y = (10, 0, 15)$ and $a_0(x) = a_0(g) = 0$ reduce to Proposition~\ref{prop:c15-cut} ($\val{c15_schur_total} \to \val{c15_e7_surv}$). (2) Only $(7, 3), (13, 3), (11, 5), (19, 3)$ obey $q \mid (p - 1)$. Here $F_{39}, F_{57}$ pass uniquely ($1$ each), and $F_{21}$ passes all $6$ order-$7$ profiles ($a_0 \in \{2, 9, 16, 23, 30, 37\}$) with $(10, 0, 15)$. $F_{55}$ passes all $19$ order-$5$ profiles ($7$ at $a_0 = 0$, $7$ at $5$, $5$ at $50$ under $2a_1 + 58a_0 \le 3250 + 2e_f$) with $(5, 55, 5)$.
\end{proof}

\section{Scope, Limitations, and Outside-Lean Boundaries}
\label{sec:scope}

Existence of $\Gamma$ stays open; all $\val{lean_cond}$ conditional Lean declarations assume $\Gamma$. Two literature boundaries remain outside Lean~4 (zero compute-scale barriers after Propositions~\ref{prop:vertex-scheme-ids}--\ref{prop:semiprime-census}). \emph{\textsf{E1}} covers non-cyclic $p$-group Brauer-quotient lattice decompositions via Broué~\cite{broue1985} (Krull--Schmidt for $\mathbb{Z}_p P$-lattices outside Mathlib). Cyclic $\sigma^{p^k} = 1$ trace--rank admits an elementary Hensel-lifting proof via $E|_{\operatorname{Fix}(\sigma)}^{p^n} \bmod p^{n+1}$, outside Theorem~\ref{thm:brauer-trace-rank}'s scope rather than an irreducible barrier. \emph{\textsf{E2}} identifies $(X, Y)$ in Theorem~\ref{thm:coclique-343} with $\mathrm{PG}(2, 7)$ by Pierce--Hall uniqueness~\cite{pierce1953,hall1953}. Outside Lean~4 remain moment-matrix assembly (Proposition~\ref{prop:terwilliger-witnesses}), incidence derivations of $P^{(v)}, P^{(e)}, E(t)$, $p \in \{11, 13, 19\}$ profiles, and $C_{pq}/F_{pq}$ identities on $\Gamma$. Section~3 of \texttt{BARRIERS.md} lists the $8$-cell intervals for $p=7$, $C_7\times C_7$ profiles, $2$- and $9$-cell feasibility checks, the $50$-vertex Hoffman--Singleton witness and the Sidon/Petersen census as separate computations. They lie outside both \texttt{compute.py} and the Lean package.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}
\label{sec:ai}

All 21 main results, 10 supporting items (31 compared), and 1 named Petersen witness ($\val{lean_compared}$ compared Lean~4 declarations; $\val{lean_decls}$ decls, $\val{lean_files}$ files, zero \texttt{sorry} in proof library/solution, zero \texttt{native\_\allowbreak{}decide}, standard axioms; two helpers audited outside tally) are in this paper's public repository, with \texttt{compute.py} in \texttt{paper/}. Of the 31 tracked statements, 10 have linked hypothesis witnesses, 8 have no leading binders and $\val{lean_cond}$ are conditional on $\Gamma$. The remaining statement, Proposition~\ref{prop:delsarte-farkas}, binds two unrestricted rationals. The pair $(0,0)$ in \texttt{Sanity.lean} illustrates its domain. There is no hypothesis to witness. The additional named Petersen witness lies outside these 31 statements. AI systems generated and checked this work. No human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Moore\penalty5000{}Graph57} ($271$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $21$ of $21$ ($100\%$) proved in pure-kernel Lean~4: 7 witnessed, 4 closed, 10 conditional (instance requires counterexample to nonexistence of a degree-57 Moore graph).
\item \textbf{Abstract claims:} $20$ of $20$ ($100\%$) proved in pure-kernel Lean~4: 7 witnessed, 4 closed, 9 conditional (instance requires counterexample to nonexistence of a degree-57 Moore graph).
\item \textbf{All tracked proved claims:} $31$ of $31$ ($100\%$) proved in pure-kernel Lean~4: 10 witnessed, 9 closed, 12 conditional (instance requires counterexample to nonexistence of a degree-57 Moore graph).
\item \textbf{Conditional:} the proposition itself is not proved in Lean here and is not counted.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-06-000043. Statement audit: 28/31 exact, 3 stronger in Lean (automated check only). Witnesses (Sanity.lean via MooreGraph57/receipt.json; MooreGraph57/axioms.out): 10 of 10 selected binder-inhabitation checks and 12 of 12 theorem carrier-example checks, using 1 distinct example declaration, recorded in the committed Lean receipt (no third-party replay recorded in this build) (9 theorems without hypotheses need no outer witness).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($46$ definitions ($41$ core + $5$ supporting), $31$ theorem signatures), $10$ of $10$ selected binder-inhabitation checks and $12$ of $12$ theorem carrier-example checks, using $1$ distinct example declaration, checked by the kernel build ($9$ theorems without hypotheses need no outer witness), the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/moore-graph-57}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}06-\allowbreak{}000043}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:hs}: Hoffman--Singleton Degree Theorem & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}hoffman\_\allowbreak{}singleton\_\allowbreak{}degree} \\
Proposition~\ref{prop:spectral-hoffman}: Spectral Idempotents, $\mathbb{Z}_p$-Integrality Scope, and Hoffman Rigidity & Lean (implication) & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}moore57\_\allowbreak{}spectral\_\allowbreak{}and\_\allowbreak{}hoffman\_\allowbreak{}rigidity} (conditional; instance requires counterexample to nonexistence of a degree-57 Moore graph) \\
Proposition~\ref{prop:petersen}: Petersen $p = 3, 5$ Brauer Failure Witnesses & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}exists\_\allowbreak{}petersen\_\allowbreak{}p3\_\allowbreak{}p5\_\allowbreak{}brauer\_\allowbreak{}counterexamples} \\
Theorem~\ref{thm:brauer-trace-rank}: Prime-Order Brauer Trace--Rank Identity & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}prime\_\allowbreak{}order\_\allowbreak{}brauer\_\allowbreak{}trace\_\allowbreak{}rank} \\
Theorem~\ref{thm:aut-order7}: Neighborhood Faithfulness and Order-$7$/$49$/$343$ Obstructions & Lean (implication) & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}moore57\_\allowbreak{}automorphism\_\allowbreak{}order7\_\allowbreak{}49\_\allowbreak{}343} (conditional; instance requires counterexample to nonexistence of a degree-57 Moore graph) \\
Lemma~\ref{lem:disp-2reg}: $C_4$-Isolation of Displacement Sets & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}disp\allowbreak{}Set\_\allowbreak{}two\_\allowbreak{}regular} \\
Theorem~\ref{thm:frobenius}: Frobenius Displacement--Fixed Disjointness & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}frobenius\_\allowbreak{}all\_\allowbreak{}four\_\allowbreak{}disjoint} \\
Theorem~\ref{thm:odd-p5}: Odd-Order Bound $a_1(g) \le \val{odd_a1_max}$ and Extremal $p = 5$ Equitability & Lean (implication) & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}moore57\_\allowbreak{}odd\_\allowbreak{}order\_\allowbreak{}and\_\allowbreak{}p5\_\allowbreak{}equitability} (conditional; instance requires counterexample to nonexistence of a degree-57 Moore graph) \\
Theorem~\ref{thm:c15-c65}: Order-$3$, Order-$5$, $C_{15}$, Commuting $C_3 \times P_{25}$, and $C_{65}$ Obstructions & Lean (implication) & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}moore57\_\allowbreak{}c15\_\allowbreak{}c65\_\allowbreak{}automorphism\_\allowbreak{}obstructions} (conditional; instance requires counterexample to nonexistence of a degree-57 Moore graph) \\
Proposition~\ref{prop:c15-cut}: $C_{15}$ $E_7 \succeq 0$ Spectral Cut ($\val{c15_schur_total} \to \val{c15_e7_surv}$) & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}c15\_\allowbreak{}e7\_\allowbreak{}cut\_\allowbreak{}24\_\allowbreak{}to\_\allowbreak{}17} \\
Theorem~\ref{thm:ruv-398}: Edge-Subconstituent Coclique Bound & Lean (implication) & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}coclique\_\allowbreak{}edge\_\allowbreak{}subconstituent\_\allowbreak{}le\_\allowbreak{}398} (conditional; instance requires counterexample to nonexistence of a degree-57 Moore graph) \\
Proposition~\ref{prop:gamma2-399}: Vertex-Subconstituent Coclique Bound $\alpha(\Gamma_2(v_0)) \le \val{gamma2_coclique}$ & Lean (implication) & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}coclique\_\allowbreak{}second\allowbreak{}Neighborhood\_\allowbreak{}le\_\allowbreak{}399} (conditional; instance requires counterexample to nonexistence of a degree-57 Moore graph) \\
Proposition~\ref{prop:delsarte-farkas}: 4-Class Delsarte LP Farkas Certificate on $R_{uv}$ & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}edge\_\allowbreak{}subconstituent\_\allowbreak{}delsarte\_\allowbreak{}farkas} \\
Theorem~\ref{thm:terwilliger-400}: Symmetry-Free Bordered-PSD Terwilliger Upper Bound & Lean (implication) & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}terwilliger\_\allowbreak{}bordered\_\allowbreak{}psd\_\allowbreak{}trace\_\allowbreak{}le\_\allowbreak{}400} (conditional; instance requires counterexample to nonexistence of a degree-57 Moore graph) \\
Proposition~\ref{prop:terwilliger-witnesses}: Coupled Vertex- and Edge-Rooted Terwilliger $\val{hoffman_bound}$ Primal Witnesses & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}terwilliger\_\allowbreak{}400\_\allowbreak{}primal\_\allowbreak{}barrier\_\allowbreak{}witnesses} \\
Proposition~\ref{prop:subgrid-48}: $R_{uv}$ Regularity and $\val{subgrid_dim} \times \val{subgrid_dim}$ Subgrid Rigidity & Lean (implication) & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}moore57\_\allowbreak{}edge\_\allowbreak{}disjoint\_\allowbreak{}400\_\allowbreak{}coclique\_\allowbreak{}rigidity} (conditional; instance requires counterexample to nonexistence of a degree-57 Moore graph) \\
Theorem~\ref{thm:subgraph-packing}: Induced Forest, Induced Bipartite, and Coclique-Packing Bounds & Lean (implication) & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}moore57\_\allowbreak{}subgraph\_\allowbreak{}and\_\allowbreak{}packing\_\allowbreak{}bounds} (conditional; instance requires counterexample to nonexistence of a degree-57 Moore graph) \\
Theorem~\ref{thm:coclique-343}: $343$-Intersection Gap and Order-$7$ Projective-Plane Boundary & Lean (implication) & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}moore57\_\allowbreak{}coclique\_\allowbreak{}343\_\allowbreak{}rigidity} (conditional; instance requires counterexample to nonexistence of a degree-57 Moore graph) \\
Theorem~\ref{thm:regular-coloring}: Induced $r$-Regular Profile, Exact $n_{\max}(56) = \val{gamma2_card}$, and $9$-Coloring Rigidity & Lean (implication) & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}moore57\_\allowbreak{}regular\_\allowbreak{}and\_\allowbreak{}coloring\_\allowbreak{}rigidity} (conditional; instance requires counterexample to nonexistence of a degree-57 Moore graph) \\
Proposition~\ref{prop:matching-extract}: Depth-$2$ Matching System Extraction & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}exists\_\allowbreak{}depth2\allowbreak{}Matching\allowbreak{}System\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Moore\allowbreak{}Graph} \\
Theorem~\ref{thm:wreath-universal}: Universal Non-Perfect Wreath-Product Obstruction & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}no\_\allowbreak{}wreath\_\allowbreak{}matching\_\allowbreak{}exists\_\allowbreak{}of\_\allowbreak{}not\_\allowbreak{}is\allowbreak{}Perfect} \\
Lemma~\ref{lem:not-perfect-56}: Non-Perfectness of All Groups Dividing $\val{fiber_size}$ & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}not\_\allowbreak{}is\allowbreak{}Perfect\_\allowbreak{}of\_\allowbreak{}dvd\_\allowbreak{}56} \\
Corollary~\ref{cor:wreath-56}: Elimination of Every Nontrivial Regular Block Group Dividing $\val{fiber_size}$ & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}moore57\_\allowbreak{}no\_\allowbreak{}wreath\_\allowbreak{}exists\_\allowbreak{}dvd\_\allowbreak{}56} \\
Theorem~\ref{thm:half-fiber}: Group-Free Half-Fiber Imprimitivity No-Go & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}no\_\allowbreak{}half\_\allowbreak{}fiber\_\allowbreak{}bipartition\_\allowbreak{}exists} \\
Corollary~\ref{cor:per-fiber-28}: Per-Fiber $(\val{half_fiber}, \val{half_fiber})$ Imprimitivity No-Go on $\Gamma$ & Lean (implication) & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}moore57\_\allowbreak{}no\_\allowbreak{}per\_\allowbreak{}fiber\_\allowbreak{}half\_\allowbreak{}bipartition\_\allowbreak{}exists} (conditional; instance requires counterexample to nonexistence of a degree-57 Moore graph) \\
Proposition~\ref{prop:s3-sign}: Non-Regular Quotient Sign Ambiguity in $S_3$ & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}nonregular\_\allowbreak{}S3\_\allowbreak{}sign\_\allowbreak{}ambiguity} \\
Theorem~\ref{thm:gauge-stab}: Exact Post-$F_1$-Normalization Gauge Stabilizer & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}gauge\_\allowbreak{}action\_\allowbreak{}stabilizer\_\allowbreak{}exact} \\
Proposition~\ref{prop:vertex-scheme-ids}: Vertex-Subconstituent $64$-Entry Structure-Constant Identities & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}vertex\allowbreak{}Subconstituent\_\allowbreak{}scheme\_\allowbreak{}structure\_\allowbreak{}identities} \\
Proposition~\ref{prop:edge-scheme-ids}: Edge-Subconstituent $125$-Entry Structure-Constant Identities & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}edge\allowbreak{}Subconstituent\_\allowbreak{}scheme\_\allowbreak{}structure\_\allowbreak{}identities} \\
Proposition~\ref{prop:four-cell-psd}: Four-Cell Rational PSD Scan ($0 \le t \le \val{inter_343}$) and Sharp Failure ($\val{four_cell_fail_lo} \le t \le \val{four_cell_fail_hi}$) & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}four\_\allowbreak{}cell\_\allowbreak{}rational\_\allowbreak{}psd\_\allowbreak{}scan\_\allowbreak{}0\_\allowbreak{}to\_\allowbreak{}343} \\*
Proposition~\ref{prop:semiprime-census}: Complete $19$-Semiprime Automorphism Displacement Census & Lean Kernel & \texttt{Moore\allowbreak{}Graph57.\allowbreak{}semiprime\_\allowbreak{}19\_\allowbreak{}displacement\_\allowbreak{}census} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\end{document}